\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,txfonts,indentfirst}
\usepackage[a4paper,textwidth=15cm,textheight=24.129cm,headheight=14pt,headsep=18pt]{geometry}
\usepackage{xcolor,etoolbox,needspace}
\definecolor{navy}{RGB}{15,57,152}
\usepackage[hyperfootnotes=false]{hyperref}
\hypersetup{colorlinks=true,linkcolor=navy,citecolor=navy,urlcolor=navy,linktoc=all,
pdftitle={Wiener-Wintner averages with modulation at polynomial sampling times},
pdfauthor={Ziming Wang},
pdfsubject={Simultaneous convergence with modulation at the sampled integers}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Q}{\mathbb Q}
\newcommand{\ind}{\mathbf 1}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\eps}{\varepsilon}
\allowdisplaybreaks[1]
\title{\bfseries Wiener--Wintner averages with modulation\\at polynomial sampling times}
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\begin{document}
\maketitle
\vspace{-1.15em}
\begingroup
\renewcommand{\thefootnote}{}
\endgroup

\begin{abstract}
Let $T$ preserve a probability measure and let $f\in L^p$, $1<p\le\infty$.
We prove that the averages of $e^{2\pi i\theta P(n)}f(T^{P(n)}x)$ converge on one set of
full measure for all real $\theta$ and all integer-valued polynomials $P$.
For noninvertible $T$ we require nonnegative sampling times.
This answers the polynomial case of a question of Weiss recorded by Bourgain
\cite[Final remarks, (3)]{Bo}, with the character evaluated at the sampled integer.
In an ergodic system, if the conditional expectation of $f$ on the Kronecker factor
vanishes, the averages tend to zero uniformly in $\theta$ for each nonconstant $P$.
\end{abstract}

\begingroup
\makeatletter
\patchcmd{\l@section}{1.0em}{0.42em}{}{}
\makeatother
\linespread{0.89}\footnotesize\selectfont
\tableofcontents
\endgroup

\section{Introduction}
\subsection{Background and motivation}

Write $\T=\R/\Z$ and $e(t)=\exp(2\pi i t)$. For a probability preserving transformation
$T$, consider the averages
\begin{equation}\label{eq:samples}
 A_{N,P}^\theta f(x)=\frac1N\sum_{n=1}^N e(\theta P(n))f(T^{P(n)}x).
\end{equation}
At the squares the weight is $e(n^2\theta)$. We ask whether these averages converge
for every frequency on a single set of full measure. In the case $P(n)=n$
the Wiener--Wintner theorem \cite{WW} gives a common set of convergence for all
frequencies. Bourgain \cite[Final remarks, (3)]{Bo} recorded a question of B.~Weiss
about the corresponding assertion for arithmetic sets. Formula~\eqref{eq:samples}
restricts both the character and the orbit to polynomial times. If $P$ has positive
degree and positive leading coefficient, it is eventually strictly increasing.
Counting its distinct positive values up to a height $X$ therefore gives the same
limiting problem, since only finitely many initial values can be lost or repeated.

For $P\in\Z[t]$ and fixed $\theta$ one can apply Bourgain's polynomial ergodic theorem
\cite[Theorem~1]{Ba} to the transformation $(x,z)\mapsto(Tx,z+\theta)$ and
the function $f(x)e(z)$. The product average is $e(z)A_{N,P}^\theta f(x)$.
Fubini's theorem gives a set of convergence that may depend on $\theta$.
The difficulty is to choose this set simultaneously for an uncountable family
of rotations. Mehlhop and S{\l}omian \cite[Section~5, (5.1)]{MS} obtain convergence
of symmetric polynomial averages for each fixed polynomial phase. They also
discuss the problem of choosing the exceptional set independently of that phase.
Fornal, Fragkos, Krause, Lacey, Mousavi and Sun \cite{FF} treat the
related problem in which the sampling times are primes.

The position of the polynomial matters. In the one-dimensional integer setting
of Fragkos and Krause \cite[Theorem~1.11]{FK} one can use a general polynomial
phase along the ordinary orbit $T^nx$. For nonlinear $P$, the maps $T^{P(n)}$
need not form an action of $\Z$. Another family, studied by Eisner and Krause
\cite{EK}, uses the weights $e(n\theta)$ on the orbit $T^{P(n)}x$. They obtain
convergence for each fixed frequency and, for squares, uniform cancellation for
$L^2$ functions on sets of uniformly badly approximable frequencies of upper
Minkowski dimension less than $1/16$. The author's earlier preprint
\cite[Theorem~1.1]{Index} treats simultaneous convergence with this index
modulation for all integer-valued polynomials of degree at least two. The proof there uses the fact that taking
a difference at a fixed lag $h$ leaves only the scalar $e(h\theta)$.
For \eqref{eq:samples} the remaining phase is
$e(\theta(P(n+h)-P(n)))$, still variable in $n$ even for squares.

There is also a spectral distinction. For irrational $\alpha$ take the circle
rotation $Tx=x+\alpha$ and $f(x)=e(x)$. When $\deg P\ge2$, the polynomial
$\alpha P(n)+n\theta$ has irrational leading coefficient for every $\theta$.
Weyl's theorem gives a zero limit at every frequency for the index modulation.
In \eqref{eq:samples} the choice $\theta=-\alpha$ gives $f(x)$ for every $N$.
This explains the role of the full Kronecker factor in the next theorem.

\subsection{Main results}

Let $(X,\mathcal B,\mu,T)$ be a probability preserving system. We take
$P\in\Q[t]$ with $P(\Z)\subseteq\Z$. If $T$ is noninvertible, we require
$P(n)\ge0$ for every $n\ge1$. We call these polynomials admissible.
In an ergodic system, $\mathcal K$ denotes the Kronecker factor, the
$\sigma$-algebra generated by the eigenfunctions of $f\mapsto f\circ T$ on $L^2(\mu)$.

\Needspace{8\baselineskip}
\begin{theorem}\label{th:ww}
Let $1<p\le\infty$ and $f\in L^p(\mu)$. There is a measurable set $X_f$ of full
measure such that, for every $x\in X_f$, the averages \eqref{eq:samples} converge
for all admissible $P$ and all $\theta\in\T$. If $T$ is ergodic and
$\E(f\mid\mathcal K)=0$, we can choose $X_f$ so that for each $x\in X_f$ and
each nonconstant admissible $P$,
\begin{equation}\label{eq:zero}
 \lim_{N\to\infty}\sup_{\theta\in\T}|A_{N,P}^\theta f(x)|=0 .
\end{equation}
\end{theorem}

In particular, in the ergodic case the limits for each nonconstant $P$ agree
simultaneously with those for $\E(f\mid\mathcal K)$. For an eigenfunction with
eigenvalue $e(\alpha)$ and nonconstant $P$, the limit is zero when $\theta+\alpha$ is irrational.
Otherwise it is $f(x)$ times the period mean of $e((\theta+\alpha)P(n))$.
The convergence in \eqref{eq:zero} is for each fixed $P$. We do not address
arbitrary arithmetic sets or independent polynomials in the phase and the iterate.

Our second result quantifies the part of a smooth average left over after removing
rational frequencies. Fix $P\in\Z[t]$ of degree $d\ge2$ and leading coefficient
$a_d$. Let $\psi\in C_c^\infty((0,\infty))$, let $N$ be a positive integer and
set $L=N^d$. On $\Z$ define
$$
 T_N^\theta f(x)=\frac1N\sum_{n\in\Z}\psi(n/N)e(\theta P(n))f(x+P(n)),
 \quad
 \Phi_{N,P}(u)=\int_\R\psi(t)e(uP(Nt)/L)\,dt .
$$
For $\eta\in\Q/\Z$ of order $q=q(\eta)$ set
$$
 \Gamma_P(\eta)=q^{-1}\sum_{n\bmod q}e(\eta P(n)),\quad
 \Xi_R=\{\eta\in\Q/\Z:R\le q(\eta)<2R\}.
$$
Fix an even real $\zeta\in C_c^\infty((-1,1))$ equal to one on $[-1/2,1/2]$,
and write $\zeta_R(u)=\zeta(100R^2u)$. Let $M_{N,R}^\theta$ be the multiplier
operator with symbol
\begin{equation}\label{eq:mainarc}
 m_{N,R,\theta}(\xi)=\sum_{\eta\in\Xi_R}\Gamma_P(\eta)
      \zeta_R(v_\eta)\Phi_{N,P}(L v_\eta),\quad v_\eta=\xi+\theta-\eta,
\end{equation}
where $v_\eta$ is represented in $[-1/2,1/2)$. The sign is chosen so that
$e(k\xi)$ acts by $f(x)\mapsto f(x+k)$. The symbols are smooth and hence
act also on bounded sequences by absolutely convergent Fourier series.
Write
$$
 E_{N,U}^\theta=T_N^\theta-\sum_{\substack{R\le U\\R\ {\rm dyadic}}}M_{N,R}^\theta,
 \quad E_N^\theta=E_{N,N^{1/20}}^\theta .
$$

\begin{theorem}\label{th:error}
Let $A>0$ and let $J$ be any interval of $L$ consecutive integers. For
$N$ sufficiently large and $f\in\ell^2(\Z)$,
\begin{equation}\label{eq:err}
 \frac1L\sum_{x\in J}\sup_{\theta\in\T}|E_N^\theta f(x)|
 \lesssim_{A,P,\psi,\zeta}(\log N)^{-A} L^{-1/2}\|f\|_{\ell^2(\Z)} .
\end{equation}
For $f\in\ell^\infty(\Z)$ the same estimate holds with $L^{-1/2}\|f\|_2$
replaced by $\|f\|_\infty$. When $P(n)=n^2$, both bounds also hold for
$E_{N,\sqrt N}^\theta$ in place of $E_N^\theta$.
\end{theorem}

The decisive point in \eqref{eq:err} is that each $x$ may use its own
frequency. We partition the circle into arcs of length $1/L$. A fixed frequency
estimate and differentiation suffice on the arcs chosen frequently. Elsewhere
we pass to the adjoint of the linearized average. Expanding just one factor of
its squared norm gives a bounded function common to all the rows. Polynomial
differencing and a quantitative inverse theorem produce a single nilsequence.
We prove that it detects only a small collection of arcs, even when the
translation and the summation interval vary from row to row.

The rational terms must also be estimated uniformly over arbitrarily many
scales. A separate maximal inequality controls their common translations.
For squarefree denominators we use correlations of complete sums over prime
fields. At higher prime powers, the density of stationary residues bounds a
finite Fourier series in absolute sum. In the special case of squares, exact
Gauss sum identities allow a shorter averaging interval in this maximal inequality.

\subsection{Organization}

Section~\ref{sec:pet} reduces the frequency concentration argument to
a statement on a single nilsequence. Section~\ref{sec:nil} proves that
statement by induction on the nilpotency step. Section~\ref{sec:sf}
treats rational translates for squarefree denominators and for quadratic Gauss sums.
Section~\ref{sec:pow} treats repeated
prime factors and passes from rational frequencies to the circle.
Section~\ref{sec:end} proves Theorems~\ref{th:error} and~\ref{th:ww}.

\subsection{Notation}

We use the following conventions.
\begin{itemize}
\item We take counting measure on $\Z$, with
$\widehat f(\xi)=\sum_x f(x)e(-x\xi)$, and Haar probability on $\T$.
We write $\|u\|_\T$ for the distance to the nearest integer.
\item For a polynomial $Q$ we denote the coefficient of a monomial $t^i$ by $[t^i]Q$.
The symbol $\E$ denotes a normalized average. We write
$[M]=\{1,\ldots,M\}$ and $[\pm M]=[-M,M]\cap\Z$ for positive integers
$M$. Dyadic parameters $R$ run through $1,2,4,\ldots$.
\item We write $U\lesssim V$ for $U\le C V$ and $U\sim V$ for
two-sided comparison. Constants may depend on fixed polynomials,
smooth cutoffs and fixed bounds on the ranges of variables.
\end{itemize}

\section{Concentration of the chosen frequencies}\label{sec:pet}

Throughout this section and the next, $C_0,B>0$ are fixed,
$N$ is sufficiently large, $L=N^d$ and
$(\log N)^{-B}\le\delta\le1/2$. We use $K$ as a variable bound of
the form
$$
           \exp\left(C(1+\log(2/\delta))^C\right).
$$
Each conclusion involving several occurrences of $K$ holds with a
single such bound. We may increase $C$ a bounded number of times.
In particular $K=N^{o(1)}$. The dimensions $m$ below are at most
$C(1+\log(2/\delta))^C$, so bounds of the form $K^{C m^C}$ are admissible.
All filtration degrees and nilpotency steps are bounded independently
of $N$ and $\delta$.

\begin{proposition}\label{prop:cluster}
Let $J$ be an integer interval in $[-C_0L,C_0L]$, let $|a|\le\ind_J$,
and let $f\in\ell^2(\Z)$ satisfy $\|f\|_2\le\sqrt L$. For any choice
of $\theta_x\in\T$, suppose
\begin{equation}\label{eq:linear}
              \left|\sum_x a(x)T_N^{\theta_x}f(x)\right|\ge\delta L .
\end{equation}
Then some arc of length at most $K/L$ contains $\theta_x$ for at
least $L/K$ distinct $x$ with $a(x)\ne0$.
\end{proposition}

We first find the sequence to which we will apply the frequency
estimate of Section~\ref{sec:nil}. We use polynomial nilsequences
$\mathcal N(t)=F(g(t)\Gamma)$ on the integers following the conventions of
\cite[Sections~2 and~3]{LSS}. Their quantitative features are recalled
in Section~\ref{sec:nil}.

\begin{lemma}\label{lem:dual}
Under \eqref{eq:linear} there is a polynomial nilsequence $\mathcal N$
of bounded degree, with dimension as above and with complexity and
Lipschitz norm at most $K$, such that for at least $L/K$ active rows
$x$ there is an interval $I_x\subseteq[-C_1 N,C_1 N]$ of length at
least $N/K$ on which
\begin{equation}\label{eq:rowcorr}
 \left|\E_{n\in I_x}\mathcal N(x+P(n))e(\theta_x P(n))\right|\ge 1/K.
\end{equation}
Here $C_1$ is fixed and a row is active if $a(x)\ne0$.
\end{lemma}

\begin{proof}
Define the adjoint average
$$
 U(y)=\frac1N\sum_n\psi(n/N)a(y-P(n)) e(\theta_{y-P(n)}P(n)).
$$
It has support in $[-C_2L,C_2L]$ and is bounded by a fixed constant.
The pairing is bilinear. In particular
$$
 \delta L\le\left|\sum_x a(x)T_N^{\theta_x}f(x)\right|
 =\left|\sum_y U(y)f(y)\right|\le\sqrt L\|U\|_2 .
$$
This is the only use of the input norm in the lemma. In $\sum_y U(y)\overline{U(y)}$
expand the first factor and change variables to $x=y-P(n)$. Since $|a|\le\ind_J$,
we obtain
$$
  \sum_{x\in J}\left|\frac1N\sum_n\psi(n/N)e(\theta_xP(n))
                               \overline{U(x+P(n))}\right|
                           \gtrsim\delta^2L.
$$
Write $\psi(n/N)=-\int_{n/N}^\infty\psi'(u)\,du$ for $n\ge1$.
The integral of $|\psi'|$ is bounded. Taking absolute values inside the
integral and summing in $x$ therefore gives one $M_0\le C_1N$ such that
$$
 \sum_{x\in J}\left|\sum_{n=1}^{M_0}e(\theta_x P(n))
              \overline{U(x+P(n))}\right|\gtrsim\delta^2 LN.
$$

Set $k=d+1$. For a finite cyclic group $G$ use the normalization
$$
 \|w\|_{U^k(G)}^{2^k}=\E_{n,h_1,\ldots,h_k\in G}
 \prod_{\omega\in\{0,1\}^k}\mathcal C^{|\omega|}w(n+\omega\cdot h),
$$
where $\mathcal C$ denotes complex conjugation. On a cyclic group of order
an integer multiple of $N$
larger than $(k+2)C_1N$ and comparable to $N$, apply the inequality
$|\E w|\le\|w\|_{U^k}$, obtained by repeated Cauchy--Schwarz, to each row
$w(n)=\ind_{[M_0]}(n)e(\theta_xP(n))\overline{U(x+P(n))}$.
A cube with all corners in $[M_0]$ lifts to an integer cube. Indeed,
lift its origin and its axial vertices to the interval and use the
corresponding integer differences, whose sums have absolute value at
most $kM_0$. The alternating sum of $P$ on this cube vanishes. Expanding
the $2^k$-th powers of the norms and using H\"older in $x$ gives
\begin{equation}\label{eq:cubes}
 \left|\sum_{x\in J}\sum_{n,h}^{*}
    \prod_{\omega\in\{0,1\}^k}\mathcal C^{|\omega|}
                 U(x+P(n+\omega\cdot h))\right|
       \gtrsim\delta^{O(1)} L N^{k+1}.
\end{equation}
The star requires $n+\omega\cdot h\in[M_0]$ for every $\omega$.
The normalization contributes $N^{k+1}$ up to a fixed factor. The lower bound uses only
$|J|\lesssim L$.

\medskip
\noindent\textit{A choice of differences preserving the degree.}
Set $h_j=2^{j-1}n+b_j$ for $1\le j\le k$. Each $b_j$ has $O(N)$
possible values, and for fixed $b$ the allowed $n$ form an interval.
The slopes $m_\omega=1+\sum_j2^{j-1}\omega_j$ are positive and
pairwise distinct. Some $b$ contributes in absolute value at least
$c\delta^C LN$ to \eqref{eq:cubes}, so the corresponding interval has length
$M_1\gtrsim\delta^{O(1)}N$. Translate the interval to $[M_1]$.
The resulting polynomials have the form
$P(m_\omega n+c_\omega)$ with $|c_\omega|\lesssim N$. Absorb their
constant terms into translates of the inputs and denote the remaining
polynomials by $Q_i$, $1\le i\le 2^k$. Their leading coefficients are
$a_dm_\omega^d$. Every difference between distinct members of the
family, including $Q_0=0$, has degree $d$.

Translate all inputs by a common integer so they are supported on
$[L']$, where $L'$ is a sufficiently large fixed multiple of $L$,
and divide by fixed bounds. We have functions of modulus at most one
satisfying
$$
 \left|\sum_x\E_{n\in[M_1]} f_0(x)\prod_{i=1}^{2^k}f_i(x+Q_i(n))\right|
                         \gtrsim\delta^{O(1)} L'.
$$
Here $f_0$ comes from $\ind_J$ and each $f_i$ for $i>0$ from $U$ or
$\overline U$. The coefficient of $n^j$ in $Q_i$ may be as large
as $O(N^{d-j})$. We give the details of the norm reduction since a
bound in terms of the largest of these coefficients would be insufficient.

\medskip
\noindent\textit{From polynomial shifts to boxes.}
Use the box norms of \cite{KKL}, with counting measure at the origin
and probability measures in the directions. Thus, writing
$\Delta_h u(x)=u(x)\overline{u(x+h)}$, we have
$$
 \|u\|_{D_1,\ldots,D_v}^{2^v}
   =\sum_x\E_{r_i,r_i'\in D_i,\ 1\le i\le v}
        \Delta_{r_1-r_1'}\cdots\Delta_{r_v-r_v'}u(x).
$$
The $D_i$ are finite nonempty multisets. Choose
$H=\lfloor c\delta^{C_3}N\rfloor$ with $C_3$ large and $c$ small.
Apply \cite[Proposition~4.9]{KKL} in dimension one with summation
length $M_1$, ambient length $L'$, parameter $T=1$ and both auxiliary
lengths equal to $H$. In particular $H\le M_1$, and we may take it
smaller than any prescribed fixed power of $\delta$ times $M_1$.
This gives
$$
 \E_{h\in[\pm H]^r}
 \|f_1\|_{C_1(h)[\pm H],\ldots,C_v(h)[\pm H]}^{2^v}
                            \gtrsim\delta^{O(1)}L'
$$
for bounded $r,v$ and nonzero multilinear polynomials $C_j$. The parameter denoted by $\delta$ in that
proposition is a lower bound $\epsilon_0=c_0\delta^{C_*}<1$ for the correlation
of the $f_i$ divided by $L'$. We take the stronger length range used on p.~79 of \cite[Section~9]{KKL},
namely $\epsilon_0^{-C}\lesssim H\lesssim\epsilon_0^C M_1$ for the
required fixed $C$. The upper bound follows by increasing $C_3$
and decreasing $c$, and the lower bound follows for large $N$ from
$\delta\ge(\log N)^{-B}$. This choice also absorbs the endpoint
errors in differencing. Indeed a shift of summation by at most $H$
costs $O(HL'/M_1)$ before normalization, since for each value of the
summation variable a product has support of size at most $L'$.
By the leading coefficient assertion in that proposition
(see also property (iv) following Definition~4.5 of \cite{KKL}), each
nonzero coefficient of $h^u$ in $C_j$ is $(|u|+1)!$ times the
coefficient of degree $|u|+1$ in a difference $Q_1-Q_i$ whose
leading term has this degree. Consequently $|u|=d-1$ and the coefficients
are bounded by $V=2d!\,|a_d|\,2^{kd}$. In particular, the lower coefficients
of the $Q_i$ enter neither $V$ nor the scale restriction below.

Now apply \cite[Theorem~1.10 and Section~9]{KKL} with multilinear
degree $d-1$. We have $r\ge d-1$, $VH^d\le L'$ and $H$ exceeds every
required fixed inverse power of $\delta$. For each $C_j$ the resulting
directions are repeated copies of the multiset sum
$$
      \sum_{u\in\{0,1\}^r} [h^u]C_j\cdot [\pm H^{|u|+1}] .
$$
We use the multi-index set in the proof of \cite[Theorem~1.10]{KKL}, specifically
(56) and the application in Section~9, p.~79. The displayed conclusion of that
theorem prints the degree in place of the number of variables. In (56) one auxiliary
variable is introduced for every $u\in\{0,1\}^r$, at scale $H^{|u|}M$ with $M=H$
here. Keep one nonzero coefficient
in each direction by \cite[Lemma~3.5(v)]{KKL}. Thus for some bounded
$t$ and integers $0<|b_i|\le V$,
\begin{equation}\label{eq:boxes}
      \|f_1\|_{b_1[\pm H^d],\ldots,b_t[\pm H^d]}^{2^t}
                              \gtrsim\delta^{O(1)}L'.
\end{equation}
If necessary append copies of $[\pm H^d]$ to reach $t\ge3$ by
\cite[Lemma~3.5(iii)]{KKL}, since $|[L']-[\pm H^d]|\le3L'$. Each such addition squares the lower
density at a cost of at most a factor three.

\medskip
\noindent\textit{Removing the progressions.}
Extend $f_1$ by zero to $\Z/Q\Z$, with $Q$ a sufficiently large fixed
multiple of $L'$, greater than $2^tL'$ and $4tVH^d+2L'$. The count
in \eqref{eq:boxes} is unchanged by this embedding. Starting with
the origin in $[L']$, no combination of the allowed steps can wrap
back into the support. The probability density of the $i$-th difference
step relative to uniform measure has nonnegative Fourier coefficients,
since they are squares of moduli. Their sum is the density at zero,
$Q/(2H^d+1)\lesssim\delta^{-O(1)}$, by injectivity on $b_i[\pm H^d]$.
Expand all these densities. A character in a step can be absorbed at
the origin and the corresponding axial vertex. The Gowers--Cauchy--Schwarz
inequality bounds each normalized cube average in modulus by
$\|f_1\|_{U^t(\Z/Q\Z)}^{2^t}$, since multiplication by a character
preserves this norm for $t\ge2$. Dividing \eqref{eq:boxes} by $Q$ gives
$$
 \delta^{O(1)}\lesssim
      \left(\frac{Q}{2H^d+1}\right)^t
                      \|f_1\|_{U^t(\Z/Q\Z)}^{2^t}.
$$
In particular $\|f_1\|_{U^t(\Z/Q\Z)}\gtrsim\delta^{O(1)}$.
The interval norm in \cite[Definition~1.1]{LSS} divides this cyclic
norm by $\|\ind_{[L']}\|_{U^t(\Z/Q\Z)}\le1$.

Apply the inverse theorem of Leng, Sah and Sawhney
\cite[Theorem~1.2]{LSS} with $s=t-1$. At norm threshold $\beta\gtrsim\delta^{O(1)}$
chosen below $1/2$, the dimension is at most $(1+\log(1/\beta))^{O_t(1)}$.
The complexity, Lipschitz norm and reciprocal correlation are at most
$\exp(O_t((1+\log(1/\beta))^{O_t(1)}))$. All these bounds are admissible
since only boundedly many values of $t$ occur. Undoing the translation
and possible conjugation yields one nilsequence satisfying
$$
                  \left|\sum_y U(y)\mathcal N(y)\right|\ge L/K.
$$
Indeed an integer translate of the polynomial sequence is still
polynomial for the same filtration. Expand $U$ once more. The inner
average on each active row is bounded by $K$ and there are at most
$O(L)$ such rows. Thus, increasing $K$, at least $L/K$ active rows have
$$
 \left|\frac1N\sum_n\psi(n/N)e(\theta_xP(n))\mathcal N(x+P(n))\right|
                               \ge 1/K.
$$
The integral formula for $\psi$ now gives a possibly different prefix
on each row with unnormalized sum of modulus at least $N/K$. Since
$\|\mathcal N\|_\infty\le K$, this yields both bounds in the lemma.
\end{proof}

\section{Frequencies detected by a nilsequence}\label{sec:nil}

\subsection{A uniform covering}

We retain the conventions on $K$ and $m$. We use a connected, simply
connected nilpotent Lie group $G$ with a cocompact lattice $\Gamma$
and a filtration
$$
 G=G_0=G_1\supseteq G_2\supseteq\cdots\supseteq G_{k+1}=\{1\},
 \quad [G_i,G_j]\subseteq G_{i+j}.
$$
The subgroups are connected and rational with respect to the lattice.
The complexity refers to an adapted Mal'cev basis with rational structure
constants of bounded height, following the conventions of \cite[Section~2]{Leng}.
We use the right invariant path metric and its quotient metric, as in
\cite[Definitions~3.3--3.5]{LSS}. Thus the lattice consists of the points with
integer coordinates in the ordered product of exponentials of the basis vectors,
and the last $\dim G_i$ vectors span $\operatorname{Lie}(G_i)$. A
polynomial sequence has the Taylor form
$g(t)=\prod_{i=0}^k g_i^{\binom{t}{i}}$ with $g_i\in G_i$.
The lower central series is denoted by $G_{(j)}$, starting with
$G_{(1)}=G$. Its last nontrivial index $s$ is the step, which can be
smaller than $k$.

\begin{proposition}\label{prop:spectrum}
Let $\mathcal N(t)=F(g(t)\Gamma)$ have degree at most $k\ge1$, dimension
at most $m$, complexity at most $K$ and $\|F\|_{\rm Lip}\le K$, with
the supremum norm included. Fix $C_4>0$. Consider all $\theta\in\T$
for which
\begin{equation}\label{eq:nilmean}
       \left|\E_{n\in I}\mathcal N(x+P(n))e(\theta P(n))\right|\ge1/K
\end{equation}
for some integer $|x|\le C_4L$ and some interval
$I\subseteq[-C_4N,C_4N]\cap\Z$ with $|I|\ge N/K$. There is a cover of
these frequencies by at most $K'$ arcs of length at most $K'/L$, where
$K'$ is another bound of the same form. The cover is common to all
the translations and intervals.
\end{proposition}

For an interval $I=b+[M]$ and a real polynomial $A$, set
$$
 \|A\|_{C^\infty[I]}=\max_{j\ge1}M^j\|\alpha_j\|_\T,
 \quad A(b+n)=\sum_{j\ge0}\alpha_j\binom nj .
$$
A constant polynomial has seminorm zero.

\begin{lemma}\label{lem:composition}
Suppose $A(t)=\sum_{i=0}^k a_i' t^i$ and
$\|A(x+P(\cdot))\|_{C^\infty[I]}\le K$ in the ranges above.
Then for an integer $D>0$ depending only on $k,P$ we have
$$
                \|D a_i'\|_\T\le K' L^{-i}\quad(1\le i\le k).
$$
\end{lemma}

\begin{proof}
Set $Q(n)=x+P(n+b)$. The restrictions $|x|\le C_4L$ and $|b|\lesssim N$
give $|[n^j]Q^i|\lesssim N^{di-j}$ for $0\le j\le di$. Multiplication by $(dk)!$ clears denominators
in the conversion from binomial to ordinary powers. For $j\ge1$ the powers of degree $j$
receive contributions only from binomial terms of index at least $j$, whose
errors are at most $K|I|^{-j}\le K'N^{-j}$. The coefficient
of $n^j$ in $(dk)! A(Q(n))$ is within $K'N^{-j}$ of an integer for
each $j\ge1$. At the top degree $dk$ this coefficient is
$(dk)!a_k'a_d^k$. Multiply the polynomial by $|a_d|^k$ and subtract
an integer multiple of $Q^k$ so that the residual multiplier of $Q^k$
has modulus at most $K'N^{-dk}$. Its contribution to the coefficient
of $n^j$ is at most $K'N^{-j}$ since
$|[n^j]Q^k|\lesssim N^{dk-j}$. Discard this residual term and repeat
with degree $k-1$. The choice
$D=(dk)!\,|a_d|^{k(k+1)/2}$ works at all stages.
\end{proof}

\subsection{Horizontal characters}

\begin{proof}[Proof of Proposition~\ref{prop:spectrum}]
We induct on $s$. In the proof we allow $K$ to increase as specified
in Section~\ref{sec:pet}. First normalize $g(0)=1$ by
\cite[Lemma~2.1]{Leng}. This is done on the original integer line.
For nontrivial $G$, Fourier approximation on the central torus
$G_{(s)}/(\Gamma\cap G_{(s)})$ by \cite[Lemma~A.6]{Leng} reduces
the problem to functions with a single vertical frequency $\xi$, so
$$
      F(wz)=e(\xi(w)) F(z),\quad w\in G_{(s)} .
$$
Here $\xi$ is a real homomorphism taking integer values on the
corresponding lattice. The last lower central subgroup is rational with admissible
height, since its Lie algebra is spanned by brackets of $s$ basis vectors. Use a
uniform approximation error smaller than both $1/100$ and a quarter of the threshold
in \eqref{eq:nilmean}. The number of terms, the frequency sizes and the new Lipschitz bounds
are at most an enlarged
$K$. One term has correlation at least the reciprocal of such a
bound. We take the union over all terms.

For $s=1$ each term is a constant of modulus at most $K$ times
$e(B(t))$, with $B$ a fixed real polynomial of degree at most $k$.
The trivial group gives the same form. Apply \cite[Theorem~4]{Leng}
on $\R/\Z$ with the nonzero character $v\mapsto e(v)$ to
$(B+\theta\,{\rm id})(x+P(n))$, which differs from the phase in
\eqref{eq:nilmean} by a constant. Use the full group through
filtration degree $kd$, taking $k\ge1$. The short length alternative
is excluded by $|I|\ge N/K$. The theorem gives a nonzero integer
$|\ell|\le K$ for which the phase multiplied by $\ell$ has
$C^\infty[I]$ seminorm at most $K$. Indeed the real kernel in that
theorem must be annihilated by the nonzero character. By
Lemma~\ref{lem:composition},
$\|D\ell([t]B+\theta)\|_\T\le K/L$. These conditions give the required
cover after taking the union over $\ell$.

Let $s\ge2$. A term of frequency zero descends to $G/G_{(s)}$, to
which induction applies. We justify the quantitative quotient bounds
below. For a nonzero frequency consider
$$
  \left(g(x+P(n)),\,\theta P(n)\right)\quad\text{on}\quad
  (G\times\R)/(\Gamma\times\Z)
$$
and the function $(z,v)\mapsto F(z)e(v)$. Choose a real lift of
$\theta$. Use the filtration with $G$ component $G_{\lceil j/d\rceil}$
at level $j\ge1$ and with the extra line present through level $d$.
The bracket condition follows from subadditivity of the ceiling
function. The new basis inserts the commuting direction at the end
of level $d$. Each Taylor exponent $\binom{x+P(n)}i$ is an integer-valued
polynomial of degree at most $di$, so the sequence is polynomial
for this filtration by closure under products. The step is still $s$,
and the final lower central subgroup is $G_{(s)}\times\{0\}$.

Apply Leng's equidistribution theorem \cite[Theorem~4]{Leng} on the
translated interval. More explicitly, in that theorem we take one variable, degree $kd$, and
step $s$. The extra character has Lipschitz norm bounded by an absolute constant.
The product function has vertical frequency $\xi$ on the last lower central
subgroup. Choose an admissible $M$ dominating its Lipschitz norm, the complexity
and $|\xi|$. Take the theorem's threshold below $1/10$ and comparable to the
reciprocal of the current $K$. Its size bounds, of the form $K^{O_k(m^{O_k(1)})}$
with the degree enlarged by the fixed factor $d$, are admissible.
The length alternative is again impossible. We obtain horizontal
characters $(\eta_j,\ell_j)$ with integer coordinates bounded by $K$,
where $\eta_j:G\to\R$ takes integer values on $\Gamma$, and
$\ell_j\in\Z$. On their common real kernel all $s$-fold commutators
are annihilated by $\xi$. Each
$\eta_j(g(x+P(n)))+\ell_j\theta P(n)$ has $C^\infty[I]$ seminorm
at most $K$. Applying Lemma~\ref{lem:composition} and ignoring the
constant $\ell_j\theta x$ gives
\begin{equation}\label{eq:eta}
 \left\|D\left([t^i](\eta_j\circ g)+\ind_{\{i=1\}}\ell_j\theta\right)\right\|_\T
                              \le K L^{-i}\quad(1\le i\le k).
\end{equation}
If some $\ell_j\ne0$, the bound for $i=1$ restricts $\theta$ to
at most $D|\ell_j|$ arcs of length at most $2K/L$. There are at most
$(2K+1)^{m+1}$ possible characters. In particular the centers can be
chosen without knowing $x$ or $I$.

\medskip
\noindent\textit{A factorization on the original line.}
It remains to handle tuples with all $\ell_j=0$. Keep an independent
subfamily spanning the same real row space. The number of possible
tuples is at most $(2K+1)^{m^2}$ up to an admissible factor. Fix one
of them and set $H=\bigcap_j\ker\eta_j$. This is a connected rational
normal subgroup containing $[G,G]$. The commutator conclusion implies
$\xi(H_{(s)})=0$, since these commutators generate the last group.
For this tuple \eqref{eq:eta} no longer involves $\theta$.

We give a version of the smooth and rational decomposition in
\cite[Lemma~A.1]{Leng} that keeps track of the filtration when the
characters become dependent on a deeper layer. We construct
$$
          g(t)=\epsilon(t)g_1(t)\gamma(t),\quad g_1(t)\in H .
$$
All three sequences will be polynomial on the original line. In the
Mal'cev basis of the Lie algebra write
$$
          \log g(t)=\sum_{i=1}^k\binom ti z_i,\quad z_i\in\operatorname{Lie}(G_i).
$$
Indeed, in the Baker--Campbell--Hausdorff expansion of the Taylor
product a bracket involving levels $i_1,\ldots,i_r$ belongs to level
$\sum i_j$, and its polynomial coefficient has degree at most
$\sum i_j$. Conversely exponentiating an expression of the displayed
form gives a polynomial sequence. One can remove the Taylor factors
in increasing order by matching the values at $1,\ldots,k$, since
after removing the first $i-1$ factors the logarithm vanishes on
$0,\ldots,i-1$ and its value at $i$ belongs to $\operatorname{Lie}(G_i)$.

Let $r$ be the number of retained rows and $A_i$ the matrix of the
differentials $D\,d\eta_j$ restricted to the basis vectors for $G_i$.
Its entries are integers of size at most $K$. Since horizontal
characters are additive, conversion in \eqref{eq:eta} to binomial
coefficients gives
$$
       A_i z_i=n_i+r_i,\quad n_i\in\Z^r,\quad |r_i|\le K L^{-i}.
$$
Each left nullspace of $A_i$ has a basis of integer vectors of size
at most $K$, by taking a maximal minor and clearing denominators.
The inner product of any such vector with $n_i$ is an integer of
absolute value at most $K/L<1$. Hence $n_i$, and also $r_i$, belong
to the real image of $A_i$, even when its rank falls. A rational
right inverse on this image, obtained from the same minor, gives
vectors $b_i,e_i$ in $\operatorname{Lie}(G_i)$ satisfying
$$
             A_i b_i=n_i,\quad A_i e_i=r_i,\quad |e_i|\le K L^{-i}.
$$
Each layer of positive rank uses one nonzero minor of size at most $m!K^m$.
Taking the product of these minors over the $k$ layers shows that the $b_i$ have a common denominator at most $K$ after
enlargement. Their numerators
need no bound. For rank zero take both vectors to be zero.

Define $\epsilon,\gamma$ by replacing $z_i$ in the logarithm by
$e_i,b_i$, respectively. Then $g_1=\epsilon^{-1}g\gamma^{-1}$
has values in $H$ by the horizontal character identities. Its Taylor
coefficients belong to $H\cap G_i$ by successive evaluation at integer
times. This construction uses only the fixed tuple and $g$, even if more
than one row led to the tuple. On the fixed range $|t|\le C_5 L$ containing the samples, the
coordinates of $\epsilon(t)$ and their first derivatives are bounded
by $K$ and $K/L$, respectively. The coordinate multiplication bounds
of \cite[Appendix~B]{Leng} thus give a distance of at most $K/L$
between successive terms. Also $\gamma(t)\Gamma$ has a period $q\le K$.
Indeed the lattice coordinates of $\gamma(t)^{-1}\gamma(t+u)$ are
polynomials in $t,u$ of bounded degree with common denominator at
most $K$, by the rational coordinate changes and the group law.
There are only $m^{O_k(1)}$ rational structure constants and coefficients
to consider. Clearing these denominators and using the bounded degree of the
coordinate maps suffices, regardless of the size of the integer numerators.
All their monomials contain $u$. Choosing $u=q$ equal to the common
denominator gives integral lattice coordinates for every integer $t$.
Only the denominators of the $b_i$ enter this calculation.

\medskip
\noindent\textit{Descent in step.}
Choose this decomposition once for each tuple. Partition the range
$|t|\le C_5L$ into at most $K$ intervals, freezing $\epsilon$ at one
value $\epsilon_j$ on each interval. The preceding increment bound,
right invariance of the metric and the Lipschitz bound on $F$ give
an error below one quarter of the current threshold if the pieces
have length at most $L/K'$ for a sufficiently large admissible $K'$.
On the class $t\equiv a\bmod q$, choose a bounded fundamental domain
representative $\gamma_a$ of $\gamma(a)\Gamma$. With
$\Gamma_H=H\cap\Gamma$ the frozen term is
$$
 F(\epsilon_j g_1(t)\gamma_a\Gamma)
    = F_{j,a}\left(\gamma_a^{-1}g_1(t)\gamma_a\Gamma_H\right),
 \quad F_{j,a}(z\Gamma_H)=F(\epsilon_j\gamma_a z\Gamma).
$$
Normality of $H$ and of the filtration subgroups shows that the
conjugated sequence is polynomial in $H$. Its coefficients can be
large, but no size bound on them is needed. The subgroup $H_{(s)}$
is central in $G$, so $\xi(H_{(s)})=0$ makes $F_{j,a}$ constant on
its cosets. We now have a nilsequence on a group of step at most $s-1$.

For clarity, the quantitative changes here can all be made with
bounds $K^{m^{O_k(1)}}$ before enlarging $K$. The real kernel $H$
and its intersections with $G_i$ have rational bases of this height
by elimination in matrices of size $O(m)$. Taking brackets of bounded
length and selecting independent vectors gives such a basis for
$H_{(s)}$ as well. The weak basis and adapted basis results
\cite[Lemmas~B.10--B.12]{Leng} apply to the induced filtration on
$H$. To take the central quotient, choose a rational basis with the
kernel last and project the other basis vectors. In exponential
coordinates the lattice is sandwiched between $q_0\Z^{\dim H}$ and
$q_0^{-1}\Z^{\dim H}$ for an integer $q_0\le K$, by the rational
basis changes and polynomial coordinate maps in both directions.
Projection preserves the two inclusions. The image lattice is discrete, and
the quotient is compact as a continuous image of $H/\Gamma_H$. The projected basis
is therefore a weak basis. The projected
filtration is rational by the same elimination. Apply
\cite[Lemma~B.11]{Leng} there. This argument also treats the quotient
by $G_{(s)}$ for a zero frequency.

The corresponding Lipschitz bounds follow by lifting small increments
in these bases. Inclusion of the subgroup and a linear section of the
quotient on Lie algebras have norm at most $K$. Coordinate changes
on the unit ball have derivative bounded by $K$, by the bounded
degree formulas. Conjugation by the bounded element $\epsilon_j\gamma_a$
has the same bound. Lift each sufficiently small right invariant
increment, sum along a path and take the infimum over lattice lifts.
Indeed, if the lifted increments end over the correct coset, the lattice
correction can be lifted through $\Gamma_H$ by the definition of the image
lattice. Any discrepancy in the central kernel has no effect on the function.
Larger increments are controlled by the supremum bound. Thus these
changes preserve the required quantitative class.

Finally the inverse image of a frozen interval under $n\mapsto x+P(n)$
is a union of $O_d(1)$ intervals by monotonicity between critical points.
For the residue restriction use
$$
 \ind_{\{x+P(n)\equiv a\bmod q\}}
       =\frac1q\sum_{v=0}^{q-1}e(v(x-a)/q)e(vP(n)/q).
$$
There are at most $K$ terms and every new sequence is bounded by $K$.
Hence some term has an unnormalized sum of modulus at least $|I|/K$.
Its interval has length at least $N/K$ and its normalized average
has modulus at least $1/K$, with the frequency shifted by $v/q$.
The tuple, frozen value, residue and shift range over fixed lists
independent of $x,I$. Apply induction to each sequence and translate
the arcs back. The depth is at most $s$, independent of the dimension.
This proves the proposition.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:cluster}]
Apply Proposition~\ref{prop:spectrum} to the single sequence in
Lemma~\ref{lem:dual}, taking $C_4\ge\max(C_0,C_1)$. One of the arcs
contains at least $L/K$ active choices after enlarging $K$.
\end{proof}

\section{Rational translates of complete exponential sums}\label{sec:sf}

\subsection{Two families of complete sums}

Recall the order $q(\eta)$ and the set $\Xi_R$ from the introduction. For an
integer $m\ge1$ and a real number $R\ge2$ write
$$
 G_m=\{\eta\in\Q/\Z:m\eta=0\},\quad
 H_R=\lceil R^{3.001}\rceil,\quad H_R^+=\lceil R^{4.001}\rceil .
$$
If $\eta=\eta_1+\eta_2$ with coprime orders, the Chinese remainder theorem gives
$\Gamma_P(\eta)=\Gamma_P(\eta_1)\Gamma_P(\eta_2)$. In particular, the components
$\eta_p$ of prime power order in $\eta=\sum_p\eta_p$ determine its complete sum.
The numerator of $\eta_p$ need not be the numerator of $\eta$.

We first prove an estimate at length $H_R$ for two families of sets $\mathcal S_R$
and weights $\Gamma$. The first family allows the polynomial to vary with the prime,
as required when passing to residue classes in Section~\ref{sec:pow}.
\begin{enumerate}
\item Choose any set of allowed primes. At each such $p$ choose a polynomial
$P_p\in\mathbb F_p[t]$ of degree $d$. We assume $p>d^3$ and permit exceptions
to both conditions at a fixed finite set of primes. Define
\begin{equation}\label{sf:local}
 W_p(a)=p^{-1/2}\sum_{n\bmod p}e(aP_p(n)/p)
       \quad(a\ne0\bmod p),\quad W_p(0)=0 .
\end{equation}
Let $\mathcal S_R$ consist of all elements of $\Xi_R$ of squarefree order
with all prime factors allowed. For $\eta=\sum_{p\mid q(\eta)}a_p/p$ set
$$
 \Gamma(\eta)=q(\eta)^{-1/2}\prod_{p\mid q(\eta)} W_p(a_p).
$$
When $P_p$ is the reduction of $P$ this gives $\Gamma_P$ on $\mathcal S_R$.
\item Take $\mathcal S_R=\Xi_R$ and $\Gamma=\Gamma_P$ with $P(n)=n^2$.
Here all prime powers occur.
\end{enumerate}
In both families we keep every reduced numerator of each allowed order.
For a finitely supported family
$v=(v_\xi)_{\xi\in\Q/\Z}$ let
$$
 U_\lambda v(x)=\sum_{\xi-\lambda\in\mathcal S_R}
               v_\xi\Gamma(\xi-\lambda)e(\xi x),
 \quad U_*v(x)=\sup_{\lambda\in\Q/\Z}|U_\lambda v(x)|.
$$
Only finitely many translates contribute to this maximum.
For an integer interval $J$ we write
$\|F\|_{2,J}=(|J|^{-1}\sum_{x\in J}|F(x)|^2)^{1/2}$.
The coefficient norm $\|v\|_{\ell^2}$ uses counting measure.

\begin{proposition}\label{sf:main}
For every interval $J$ of length at least $H_R$,
\begin{equation}\label{sf:max}
                \|U_*v\|_{2,J}\lesssim R^{-10^{-8}}\|v\|_{\ell^2}.
\end{equation}
This holds for either family above. It also holds on a common period
with normalized counting measure. Its constant depends only on $d$ and the fixed exceptional
set of primes.
\end{proposition}

We write $A\preceq B$ if $A\lesssim_\eps R^\eps B$ for every $\eps>0$,
with the other dependence as above. In particular the divisor function
$\tau(n)$ satisfies $\tau(n)\preceq1$ for $1\le n\le R^{O(1)}$.
Indeed, for any $\theta>0$ the inequalities $k+1\le 2^k\le p^{\theta k}$
hold for all sufficiently large primes, and for each remaining prime
$\sup_{k\ge0}(k+1)p^{-\theta k}<\infty$.
The same convention absorbs any fixed constant raised to the number
of distinct prime factors. All estimates below may assume that $R$
is sufficiently large. For bounded $R$ the proposition follows from
the triangle inequality and the bounded number of terms per translate.

\subsection{Correlation of two local factors}

\begin{lemma}\label{sf:correlation}
For each nonexceptional $p$, $\|W_p\|_\infty\lesssim_d1$.
For each fixed unit $c_p$ modulo $p$ we have
\begin{equation}\label{sf:corr}
 \sum_{k\bmod p}\sup_{a,b\bmod p}
 \left|\sum_{j\bmod p} W_p(c_pj+a)\overline{W_p(c_pj+b)}e(kj/p)\right|
                             \lesssim_d p^{3/2}.
\end{equation}
\end{lemma}

\begin{proof}
We use the estimate of Chalk and Smith \cite[Theorem~2, (38)]{sfChalk}.
For $p>d^3$ their theorem bounds the complete sum of an additive character
on an affine plane curve by $O_d(\sqrt p)$ if the curve and polynomial phase
have degrees at most $d$ and the phase is nonconstant on every geometric
irreducible component. The last hypothesis is their condition (9).
On the line $Y=0$ this gives the stated bound for $W_p$.

If $a=b$, the modulus of the inner sum in \eqref{sf:corr} equals that
of the unnormalized Fourier transform of $|W_p|^2$ at frequency
$-k/c_p$, independently of $a$. By Parseval and Cauchy--Schwarz the
sum over $k$ is at most $p^{3/2}\|W_p\|_\infty^2$.
For $a\ne b$ temporarily restore the value $\sqrt p$ at zero in
\eqref{sf:local}. The change in the inner sum is $O_d(\sqrt p)$,
since at either altered point the other factor is evaluated at a
nonzero argument. Expanding and summing in $j$ gives
$$
 \sum_{\substack{m,n\bmod p\\ c_p(P_p(m)-P_p(n))=-k}}
                       e((aP_p(m)-bP_p(n))/p).
$$
On the indicated curve the phase is $(a-b)P_p(m)$ plus a constant.
A fiber of $P_p(m)$ on this curve has finitely many geometric points,
since fixing the value leaves finitely many possibilities for both $m$
and $n$. Thus the phase is nonconstant on every component.
The curve estimate gives $O_d(\sqrt p)$ uniformly in $k,a,b$ with
$a\ne b$. Together the two cases prove \eqref{sf:corr}.
\end{proof}

\subsection{Products of local factors}

We record the extra information available for the second family. For a prime
$p$, a unit $a$ and $r\ge1$ let $S_r(a,p)=\sum_{n\bmod p^r}e(an^2/p^r)$ and
$S_0(a,p)=1$. For odd $p$ and $r\ge2$, summing first in $t$ after writing
$n=b+p^{r-1}t$ forces $p\mid b$. Hence $S_r(a,p)=p S_{r-2}(a,p)$.
If $\chi_p$ denotes the quadratic character, extended by zero, the number of
square roots of $z$ modulo $p$ is $1+\chi_p(z)$. Thus
$$
 p^{-r/2}S_r(a,p)=
 \begin{cases}
 1 &\text{if $r$ is even},\\
 \epsilon_p\chi_p(a) &\text{if $r$ is odd},
 \end{cases}
 \quad \epsilon_p=p^{-1/2}\sum_{z\bmod p}\chi_p(z)e(z/p).
$$
Here $|\epsilon_p|=1$, since the squared modulus of $\sum_n e(n^2/p)$ is
$\sum_{h,n} e((2hn+h^2)/p)=p$. At $p=2$ the first three sums are
$0$, $2(1+e(a/4))$ and $4e(a/8)$. For $r\ge4$ the shift by $2^{r-2}$
changes the sign on odd inputs. The even inputs give $S_r(a,2)=2S_{r-2}(a,2)$.
Consequently $2^{-r/2}S_r(a,2)$ is bounded by $\sqrt2$ and depends only
on $a$ modulo $2^{\min(r,3)}$.

For either family the following product estimate will be used. Given $h\ge1$,
let $m(j)$ range over the following functions on $\Z/h\Z$.
In family (i), $h$ is squarefree with allowed prime divisors and
$m(j)=\prod_{p\mid h}W_p(c_pj+a_p)$, where the $c_p$ are fixed units and
each $a_p$ is arbitrary modulo $p$. In family (ii) take the product of one
factor at each odd prime $p\mid h$ chosen from
$$
 1,\quad \ind_{\{j+a_p\ne0\bmod p\}},\quad \chi_p(j+a_p)
 \quad(a_p\bmod p),
$$
and a factor of modulus at most $\sqrt2$ and period dividing $(8,h)$.
We use probability measure on the output and counting measure for the coefficients.
Then
\begin{equation}\label{sf:mask}
 \left\|\sup_m\left|\sum_{j\bmod h} z_j m(j)e(jx/h)\right|\right\|_{L^2_{x\bmod h}}
       \lesssim_\eps h^{1/4+\eps}\|z\|_{\ell^2}.
\end{equation}

To prove this, choose a maximizing $m_x$ for each row $x$.
For family (i) the local bound on the sum over frequencies of the largest absolute
correlation is \eqref{sf:corr}. At finitely many exceptional primes one can
use the trivial estimate with a fixed extra factor. In family (ii) the same
bound for two characters follows from \eqref{sf:corr} with $P_p(n)=n^2$
and $c_p=1$, since $W_p=\epsilon_p\chi_p$. This use of the curve estimate
excludes only finitely many small primes. A character paired with a constant
or indicator has correlation at most $\sqrt p+1$, by the Gauss sum identity.
Two constants or indicators give at most two at nonzero frequency and at most
$p$ at zero. Thus taking the maximum over all these types still costs $O(p^{3/2})$
after summation in the frequency.

Write $h_0=h$ in family (i) and $h_0=(8,h)\prod_{p\mid h,\,p>2}p$ in family (ii).
The inner product of the rows with entries $m_x(j)e(jx/h)$ and $m_y(j)e(jy/h)$
vanishes unless $x-y=(h/h_0)u$ modulo $h$. In that case it equals $h/h_0$
times the correlation modulo $h_0$ at $u$. By the Chinese remainder theorem
the local frequencies run independently through their residue classes as $u$
runs modulo $h_0$. The factor at two in family (ii) costs an absolute constant.
It follows that the absolute row sums of the Gram matrix divided by $h$
are at most
$$
 \frac C{h_0}\prod_{p\mid h_0}(C_d p^{3/2})
 \lesssim_\eps h^{1/2+2\eps}.
$$
The column sums obey the same bound by symmetry. Schur's test gives \eqref{sf:mask}.

\subsection{Counting and the first reduction}

We will use an elementary estimate for short averages. Partition $\T$
into intervals $K$ of length $1/|J|$. Then
\begin{equation}\label{sf:bins}
 \left\|\sum_\xi a_\xi e(x\xi)\right\|_{2,J}^2
       \lesssim \sum_K\left(\sum_{\xi\in K}|a_\xi|\right)^2 .
\end{equation}
After a translation, majorize the averaging weight by a constant times
$|J|^{-1}\exp(-x^2/|J|^2)$. Its Fourier transform is bounded by a
constant times $(1+|J|\dist(\xi,\Z))^{-3}$ by Poisson summation.
Expanding the square and summing according to the cyclic distance
between intervals proves \eqref{sf:bins}.
Distinct differences of elements of $\Xi_R$ have separation at least
$1/(16R^4)$, since their orders are at most $4R^2$. Thus for sufficiently
large $R$ an arc of length $100/H_R^+$ contains at most one difference.
At length $H_R$ we need a finer count.

For $\eta\in\Xi_R$ and $1\le A\le4R^2$, and for $\delta\in\Q/\Z$,
we have
\begin{equation}\label{sf:count}
\begin{aligned}
 \#\{\eta'\in\Xi_R:q(\eta-\eta')\le A\}&\preceq A,\\
 \#\{\eta\in\Xi_R:\eta-\delta\in\Xi_R\}&\preceq R^2/q(\delta).
\end{aligned}
\end{equation}
Write $(a,b)$ and $[a,b]$ for the greatest common divisor and the
least common multiple. If $n=q(\eta)$, $r=q(\eta')$ and $v=q(\eta-\eta')$,
then $r/(r,v)=n/(n,v)$ since $v\eta=v\eta'$.
Each divisor $k=(r,v)$ of $v$ determines $r$ and satisfies $k\le2(n,v)$.
The intersection $G_r\cap(\eta+G_v)$ has at most $k$ elements.
Sum the bound $2\tau(v)(n,v)$ over $v\le A$, using
$\sum_{v\le A}(n,v)\le A\tau(n)$.
For the second estimate take $n=q(\eta)$, $r=q(\eta-\delta)$
and $D=q(\delta)$. Then $[n,r]=Ds\le4R^2$ for some positive integer $s$.
There are at most $\tau(Ds)^2$ choices for $n,r$, and
$G_n\cap(\delta+G_r)$ has at most $(n,r)=nr/(Ds)\le4R^2/(Ds)$
points. Summation in $s$ proves \eqref{sf:count}.

For any arc $D$ of length at most $100/H_R$ and $0<\gamma<10^{-3}$, we obtain
\begin{equation}\label{eq:nearby}
 \#\{(\eta,\eta')\in\Xi_R^2:\eta-\eta'\in D,\ q(\eta-\eta')>R^{1+\gamma}\}
 \preceq R^{1-\gamma}.
\end{equation}
Indeed differences of orders in $[V,2V)$ are separated by at least $1/(4V^2)$.
By \eqref{sf:count} the number of pairs in this range is at most
$R^{2+o(1)}(V^{-1}+V/H_R)$. Sum over dyadic $V$ from $R^{1+\gamma}/2$
to $4R^2$ and use $R^4/H_R\le R^{1-10^{-3}}$.
If $D$ contains a difference of order at most $R^{1+\gamma}$, it cannot contain
any other distinct difference for sufficiently large $R$, since their distance
would be at least $1/(4R^{3+\gamma})$.

Lemma~\ref{sf:correlation} and the Gauss sum formulas give
$|\Gamma(\eta)|\preceq R^{-1/2}$ in both families.
Thus for any fixed $\lambda$,
\begin{equation}\label{sf:one}
 \|U_\lambda v\|_{2,J}^2\preceq R^{-1}\sum_{\xi\in\lambda+\mathcal S_R}|v_\xi|^2,
 \quad |U_\lambda v(x)|\preceq R^{-1/2}\sum_{\xi\in\lambda+\mathcal S_R}|v_\xi|,
\end{equation}
where we used \eqref{sf:bins} and separation inside the translate.

Suppose $\|v\|_{\ell^2}\le1$ and a family of translates $\mathcal L$
satisfies $\sum_{\xi\in\lambda+\mathcal S_R}|v_\xi|^2\le R^{-b}$
for each $\lambda\in\mathcal L$, where $0<b\le10^{-6}$.
Then
\begin{equation}\label{sf:light}
           \|\sup_{\lambda\in\mathcal L}|U_\lambda v|\|_{2,J}
                         \preceq R^{-b/4}.
\end{equation}
In the expansion of $|U_\lambda v|^2$ separate pairs with
$q(\xi-\xi')\le R^{1+b/2}$. Their absolute contribution is
$\preceq R^{-1} R^{1+b/2} R^{-b}$ pointwise, by \eqref{sf:count} and
$2|v_\xi v_{\xi'}|\le|v_\xi|^2+|v_{\xi'}|^2$.
Write $W_\lambda$ for the remaining sum.
At fixed $\lambda$, each arc of length $1/|J|$ contains differences from
at most $R^{1-b/2+o(1)}$ of the remaining pairs by \eqref{eq:nearby}.
For a given input pair its exact difference is fixed, so \eqref{sf:count}
bounds the number of contributing translates by the same quantity.
Apply \eqref{sf:bins} to the differences, use Cauchy--Schwarz within each
arc and sum over translates to get
$$
       \sum_{\lambda\in\mathcal L}\|W_\lambda\|_{2,J}^2
       \preceq R^{-2}(R^{1-b/2})^2\sum_{\xi,\xi'}|v_\xi|^2|v_{\xi'}|^2
       \le R^{-b}.
$$
The square root controls the normalized $L^1$ norm of $\sup_\lambda|W_\lambda|$.
The part of small order was already bounded by $R^{-b/2+o(1)}$ pointwise.
Taking a further square root gives \eqref{sf:light}.

Set $\tau_0=10^{-6}$, $b_1=\tau_0/10$ and $b_2=\tau_0$.
Whenever a translate contains more than $R^{-b_1}$ of the remaining
squared mass, remove the entire part of the input there.
There are at most $R^{b_1}$ such parts and the remainder is controlled
by \eqref{sf:light}. Translating one removed part in frequency only
changes the output by a modulation and relabels $\lambda$.
We may therefore consider an input supported on $\mathcal S_R$.
For $q(\lambda)\le R^{1-\tau_0}$ sum the first estimate of
\eqref{sf:one} over $\lambda$ and use the first estimate of
\eqref{sf:count} for the occurrences of each input frequency.
For $q(\lambda)\ge R^{1+\tau_0}$ use Cauchy--Schwarz in the second
estimate of \eqref{sf:one} and the intersection count in
\eqref{sf:count}. Each range costs $\preceq R^{-\tau_0/2}$ in the
maximal norm. On the remaining translates repeat the removal with
threshold $R^{-b_2}$. The remainder is again covered by
\eqref{sf:light}. This leaves at most $R^{b_2}$ parts supported on
intersections
\begin{equation}\label{sf:inter}
 \mathcal S_R\cap(\lambda_0+\mathcal S_R),\quad
            R^{1-\tau_0}\le D=q(\lambda_0)\le R^{1+\tau_0}.
\end{equation}
We will bound the maximum over all translates for each such part.

\subsection{An intersection of translates}

Assume $\supp v$ is contained in \eqref{sf:inter} and
$\|v\|_{\ell^2}\le1$. For $\xi$ in the intersection write
$q(\xi)=gm$, $q(\xi-\lambda_0)=gn$ with $(m,n)=1$.
The numerator of their difference over $gmn$ is coprime to $mn$.
Hence $D=hmn$ and $g=hs$ for some positive integers $h,s$.
Also $1/2<m/n<2$. There are at most $\tau(D)^2$ triples $(h,m,n)$.
Fix a triple. Choose $\xi_0\in G_{hm}$ with $\xi_0-\lambda_0\in G_{hn}$,
using $G_{hm}+G_{hn}=G_D$. Since $hsm$ and $hsn$ both annihilate
$\xi-\xi_0$, their greatest common divisor $hs$ does as well.
Set $S=R/(hm)$. We have $S\le s<2S$, $S>1/2$ and
\begin{equation}\label{sf:scale}
             \tfrac12 R^{1-\tau_0}\le hS^2
                     =R^2 n/(Dm)\le 2R^{1+\tau_0}.
\end{equation}

Translate this part by $-\xi_0$ and relabel the frequencies.
In family (i), $D$ is squarefree and has only allowed prime factors.
The same holds for the orders of the translated inputs and all contributing
translates, since $q(\xi_0)$ divides $D$ and this property is preserved
under differences. Family (ii) imposes no such restriction.
From now on write $s=q(h\xi)\le2S$ and $u=q(h\lambda)$.
We have $q(\lambda)\le4RhS$ whenever the term is nonzero, since
$q(\xi)\le hs$ and $q(\xi-\lambda)<2R$.
Fix
$$
       \nu=10\tau_0,\quad\kappa=20\tau_0,\quad\vartheta=1000\tau_0 .
$$
There are $O(hS^2R^{-2\nu})$ translates with $u<SR^{-\nu}$, since
multiplication by $h$ has fibers of size $h$ and there are at most $u$
points of order $u$. By the square sum of \eqref{sf:one} their cost is
$\preceq R^{\tau_0/2-\nu}$.

For $u>SR^\nu$ fix $s$. Write $q'=q(\xi-\lambda)$. Since $hs\xi=0$,
we have $q'/(q',hs)=u/(u,s)$. The divisor $(q',hs)$ of $hs$
determines $q'$ and the intersection $G_{hs}\cap(\lambda+G_{q'})$
has size at most $(q',hs)<2R(u,s)/u$.
Thus the total number of frequencies for such a translate is
$\preceq (R/u)\sum_{s\le2S}(u,s)\preceq RS/u$.
The second estimate in \eqref{sf:one} and Cauchy--Schwarz give a
pointwise bound $\preceq R^{-\nu/2}$.

For the remaining translates we have
\begin{equation}\label{sf:mid}
                         SR^{-\nu}\le u\le SR^\nu .
\end{equation}
For each one, any subsum over $(s,u)>R^\kappa$ is bounded
pointwise by $R^{(\tau_0-\kappa)/2+o(1)}$.
Indeed the number of possible $s$ is at most
$2S\sum_{a\mid u,\,a>R^\kappa}a^{-1}\preceq S R^{-\kappa}$,
each having at most $2hS$ input frequencies.
Apply \eqref{sf:scale} and Cauchy--Schwarz.

\subsection{Large and small common subgroups}

Suppose first that $h\ge R^\vartheta$.
Group the input frequencies by $h\xi$. There are $O(S^2)$ groups,
each of the form $\xi=\xi_*+i/h$, $0\le i<h$, after filling in zeros.
For fixed $\lambda$ write
$$
   \xi_*+i/h-\lambda=(a'+iw)/(hw),\quad
   w=q(h(\xi_*-\lambda))\le su,\quad (a',w)=1 .
$$
For each possible $b=(a'+iw,h)$ we have $(b,w)=1$. The condition
$b\mid a'+iw$ therefore selects a single residue $i_0$ modulo $b$. Write $i=i_0+bj$, $h'=h/b$ and
$a=(a'+i_0 w)/b$. The target frequency is $(a+jw)/(h'w)$, and we
require $(a+jw,h')=1$ and $R\le h'w<2R$.

In family (i), $(h,w)=1$ by squarefreeness. At primes dividing $w$
the component modulo one is independent of $j$. At $p\mid h'$ its numerator over $p$ is
$$
    (a+jw)(h'w/p)^{-1}
                =(h'/p)^{-1}j+a(h'w/p)^{-1}\pmod p .
$$
In particular the slope is independent of $\lambda$ and $w$.
The convention $W_p(0)=0$ imposes the remaining coprimality condition.
In family (ii), at any odd prime dividing $w$ the numerator is a fixed unit
modulo that prime, even when the prime divides $h'$. At an odd prime dividing
$h'$ but not $w$, the Gauss sum formulas with the coprimality test give an
indicator or a shifted quadratic character times a scalar of modulus one.
The unit used in passing to the prime power component depends only on $h'w$.
If $2^e$ and $2^f$ are the exact powers of two in $h'$ and $w$, respectively,
the numerator modulo $2^{\min(3,e+f)}$ depends on $j$ with period dividing
$2^{\min(3,e)}$, including the test for oddness when needed.

In both cases, up to a modulation the output in this residue class has the form
in \eqref{sf:mask}, multiplied by a scalar of modulus
$\preceq R^{-1/2}$. We can use \eqref{sf:mask} on $J$ since the
squared maximum is periodic of period $h'\le h\lesssim R^{1+\tau_0}$
and the average of a nonnegative function on an interval at least as
long as its period is at most twice its period average.
For a fixed $b$ maximize over $i_0$ by a square sum. These input vectors
have disjoint coordinates. Sum over $b\mid h$ by the triangle inequality
and over the $O(S^2)$ groups by Cauchy--Schwarz. For the translates
in \eqref{sf:mid} this gives
\begin{equation}\label{sf:large}
 \|\sup_{\lambda\ \text{satisfying }\eqref{sf:mid}}|U_\lambda v|\|_{2,J}
            \preceq S R^{-1/2}h^{1/4}
               \lesssim R^{\tau_0/2}h^{-1/4}\le R^{-249\tau_0}.
\end{equation}

Suppose next that $h<R^\vartheta$. For the translated input and shift
write $a=q(\xi)$ and $b=q(\lambda)$. Since $(a,b)\le h(s,u)$, we can
discard all terms with $(a,b)>R^{\vartheta+\kappa}$ by the pointwise
estimate following \eqref{sf:mid}. Impose no further condition on $(s,u)$.
Group $a,b$ in dyadic intervals $[A,2A),[B,2B)$.
Only $AB\ge R/4$ is needed, and there are $O((1+\log R)^2)$ pairs of
intervals. Fix $g=(a,b)\le R^{\vartheta+\kappa}$.
Write $\xi_p,\lambda_p$ for the components of prime power order.
For a prime $p\mid g$ let $e_p$ be its exponent in $g$. Choose which of the two
orders $a,b$ has smaller exponent at $p$, allowing equality as a third case.
If the exponents differ, fix the component on the smaller side, of order $p^{e_p}$,
and assign the local factor of $\xi_p-\lambda_p$ to the other side.
Its order is the larger power of $p$. In case of equality fix $\lambda_p$,
specify the exponent $j_p\in[0,e_p]$ of $q(\xi_p-\lambda_p)$ and assign both
this test and the factor to the input side. Order one contributes the factor one.
Set $g_0=\prod_p p^{e_p-j_p}$, with the product over equal exponents at primes of $g$.
Then the remaining size condition is the interval restriction
\begin{equation}\label{sf:shell}
 q(\xi-\lambda)=\frac{ab}{gg_0},\quad Rgg_0/b\le a<2Rgg_0/b .
\end{equation}

For these data, write the weight as $L(\xi)M(\lambda)$, including the dyadic
restrictions and all separate tests of valuations and fixed components.
For primes outside $g$ include the local factor at $\xi_p$ in $L$ and that
at $-\lambda_p$ in $M$. We provisionally allow both these components to be
nonzero. No side has lost a denominator factor larger than $p^{e_p}$ at $p\mid g$.
Hence the bounds on the local sums give
$$
 |L(\xi)|\preceq\sqrt{g/A},\quad |M(\lambda)|\preceq\sqrt{g/B}.
$$
To exclude extra common primes, let $b_*$ be the product of the primes
dividing $b$ and not dividing $g$. Use
$$
 \ind_{\{(a,b_*)=1\}}=\sum_{\substack{t\mid b_*\\t\mid a}}\mu(t),
$$
where $\mu$ denotes the M\"obius function. For fixed $\lambda$ there are
at most $\tau(b)$ summands. By \eqref{sf:shell} the maximal contribution of
the fixed data is bounded, up to a factor $R^{o(1)}$, by
$$
 \sqrt{g/B}\sup_{t,I}
 \left|\sum_{\substack{\xi:\ t\mid q(\xi)\\ q(\xi)\in I}}
               v_\xi L(\xi)e(\xi x)\right| ,
$$
where $I$ ranges over intervals of denominators. The coefficients in this
sum are independent of $b$.

For each $t$ decompose an interval of denominators into at most two
dyadic blocks at each of $O(1+\log R)$ levels.
At each level dominate the maximum by the square sum over the disjoint
blocks. The frequencies have denominators at most
$2hS\lesssim R^{1+\tau_0}$ and hence are separated by more than
$1/|J|$. Thus \eqref{sf:bins} bounds each squared norm by a constant
times the coefficient energy in that block.
After summation over levels take the square sum over $t$.
Each frequency occurs at most $\tau(a)$ times, giving a total norm
$\preceq g/\sqrt{AB}\lesssim gR^{-1/2}$ for the fixed data.
The three cases at each prime cost at most $\tau(g)^2$ choices
altogether. There are at most $g$ choices for the fixed components and
$\tau(g)$ choices for the exponents $j_p$. Summation over $g$ and the dyadic intervals
therefore costs $\preceq R^{-1/2+3(\vartheta+\kappa)}$.

\begin{proof}[Conclusion of the proof of Proposition~\ref{sf:main}]
For a single intersection \eqref{sf:inter}, the bound \eqref{sf:large},
the small subgroup bound and the three discarded ranges each
save at least $R^{2\tau_0}$ up to $R^{o(1)}$. Summing over the triples
$(h,m,n)$ costs a divisor factor.
The two removals and \eqref{sf:light} now yield
$$
       \|U_*v\|_{2,J}\preceq R^{-b_1/4}
        +R^{b_1-\tau_0/2}+R^{b_1-b_2/4}+R^{b_1+b_2-2\tau_0}
                             \quad(\|v\|_{\ell^2}\le1).
$$
The largest exponent is $-2.5\cdot10^{-8}$, which gives
\eqref{sf:max}. Taking $J$ to consist of sufficiently many full periods
gives the common-period version.
\end{proof}

\section{Powerful factors and continuous frequency shifts}\label{sec:pow}

\subsection{The interval estimate}

Keep the notation of Section~\ref{sec:sf}. The Fourier transform on
$\Z$ uses $e(-x\xi)$. For a finite set $\mathcal S\subset\T$ with
weights $w_\eta$, define the maximal operator
$$
 \mathcal M(\mathcal S,w,H)f(x)=
  \sup_{\substack{\theta\in\T\\ I\subseteq[-1/H,1/H]}}
    \left|\sum_{\eta\in\mathcal S}w_\eta
      \int_{\theta+\eta+I}\widehat f(\xi)e(x\xi)\,d\xi\right|,
$$
where $I$ ranges over intervals. The endpoints relative to the centers
are common to all the integrals. Countably many parameters suffice
by continuity. We prove the following estimate.

\begin{proposition}\label{pow:main}
Fix $P\in\Z[t]$ of degree $d\ge2$. Set
$c=1/(8(d-1))$ and $\sigma_P=10^{-14} c^2$.
Then for $R\ge2$,
\begin{equation}\label{pow:interval}
       \|\mathcal M(\Xi_R,\Gamma_P,H_R^+) f\|_{\ell^2(\Z)}
                        \lesssim_P R^{-\sigma_P}\|f\|_2.
\end{equation}
When $P(n)=n^2$, the estimate also holds with $H_R$ in place of $H_R^+$
and $10^{-10}$ in place of $\sigma_P$.
\end{proposition}

The small power suffices because $R$ will be summed over powers of two.
The estimate first requires an interval version of Proposition~\ref{sf:main}
and then, for general $P$, a separate argument at prime powers. A large complete sum at a
prime power can come from many stationary residues. We use their density
to control the absolute sum of the inverse Fourier coefficients on the
whole group of that order.

\subsection{Paths and partial Fourier integrals}

In the proof write $\|\,\cdot\,\|_{2,H}$ for the normalized norm on
$\{1,\ldots,H\}$ and use the grid of $H$ equal half-open intervals of
length $\varrho=1/H$ in $[0,1)$.

For a continuous path $v$ on a compact interval with values in a normed
space $E$ write
$$
 V^\rho_E(v)=\sup_t\|v(t)\|_E+
   \sup_{t_0<\cdots<t_s}
   \left(\sum_{i=1}^s\|v(t_i)-v(t_{i-1})\|_E^\rho\right)^{1/\rho}.
$$
We omit $E$ for scalars. Suppose $\mathcal T$ assigns a function on
$\{1,\ldots,H\}$ to each vector in $E$ and satisfies
$$
 |\mathcal T u-\mathcal T v|\le |\mathcal T(u-v)|,\quad
 \|\mathcal T u\|_{2,H}\le A\|u\|_E,\quad
 \|\mathcal T u\|_\infty\le B\|u\|_E,\quad 0<A\le B.
$$
Then for $\rho>2$,
\begin{equation}\label{pow:path}
 \left\|\sup_t|\mathcal T v(t)|\right\|_{2,H}
     \lesssim_\rho A^{2/\rho} B^{1-2/\rho} V^\rho_E(v).
\end{equation}
Normalize the variation to one. For each $m\ge0$ approximate $v$ by a
step function to accuracy $2^{-m}$, starting with the left endpoint
and replacing the current value when the distance first reaches $2^{-m}$.
There are at most $1+2^{m\rho}$ pieces. Consecutive approximations
differ by a step function with $O(2^{m\rho})$ pieces of norm
$O(2^{-m})$. Include the first approximation at $m=0$.
For the contribution at level $m$ use either a square sum over the pieces
or the pointwise bound, obtaining
$C 2^{-m}\min(A2^{m\rho/2},B)$. Sum the two geometric series with
transition at $2^{m\rho/2}=B/A$. The approximations converge uniformly,
so this proves \eqref{pow:path}.

For $x\in\Z$ write $d\mu_x(\xi)=\widehat f(\xi)e(x\xi)\,d\xi$.
Use $[0,1)$ as the fundamental interval and the grid of length $\varrho$
in \eqref{sf:bins}. For a grid interval $K$ let $v_K(x)$ denote the
$\rho$-variation of the function $t\mapsto\int_{\inf K}^t d\mu_x$ on
the closure of $K$. We have
\begin{equation}\label{pow:car}
                   \sum_{x\in\Z}\sum_K v_K(x)^2\lesssim_\rho\|f\|_2^2.
\end{equation}
For each $K$ apply the variation norm Carleson theorem of Oberlin,
Seeger, Tao, Thiele and Wright \cite[Theorem~1.2]{powOSTTW} on $\R$
with exponent two and Fourier data $\ind_K\widehat f$.
Here $\rho'=\rho/(\rho-1)<2$. The cited variation is homogeneous.
Each primitive starts at zero, so its supremum norm is also controlled by
that variation. Approximation by smooth data on a fixed
compact frequency interval gives uniform convergence of all partial
integrals and hence the bound by lower semicontinuity.
To restrict the variation to integer points, reproduce each partial
integral on $\R$ by convolution with a Schwartz kernel whose Fourier
transform equals one on $[0,1]$. The variation at integer $x$ is bounded
by the convolution of the absolute kernel with the real-line variation.
Cauchy--Schwarz, integrability of the kernel and boundedness of the sum of
its absolute integer translates give the same bound in $\ell^2(\Z)$.
Indeed for the reproducing kernel $\kappa$ and real-line variation $V$,
$$
 \sum_{n\in\Z}(|\kappa|*V)(n)^2
 \le\|\kappa\|_1\sup_y\sum_{n\in\Z}|\kappa(n-y)|\,\|V\|_{L^2(\R)}^2 .
$$
Summation over the disjoint intervals proves \eqref{pow:car} by Plancherel.
The argument also applies to a single interval of length at most one
and controls all subinterval integrals there.

If the integrand on $K$ is multiplied by a function of bounded variation,
the new variation is at most a constant times $v_K(x)$ times the sum
of the supremum norm and total variation of the multiplier.
Indeed, integration by parts on each interval of a partition bounds the
integral by this sum times the largest partial integral starting at the
left endpoint of that interval. The latter partial intervals are disjoint
and can be included in a common partition.
We apply this observation on boundedly many adjacent grid intervals,
splitting at zero if needed.

\subsection{A bound for selected pairs of centers}

The following calculation will be used for two different sets of
denominators. Let $\mathcal S\subseteq\Xi_R$, $H\in\{H_R,H_R^+\}$ and
$|w_\eta|\le A_0$ for all $\eta\in\mathcal S$.
Let $\mathcal D\subseteq\mathcal S^2$ be a set of ordered pairs such that
each arc of length $100/H$ contains differences $\eta-\eta'$
from at most $M_0$ pairs in $\mathcal D$. We may take $1\le M_0\lesssim R^2$.
At fixed $x$, restrict $\mu_x$ to any union of grid intervals, writing
$\mu_x'$ for the restriction. For $\lambda\in G_H$ and $|t|\le2\varrho$
set
$$
 C_\eta(z,\lambda,t)=w_\eta\int_{-2\varrho}^t
           e(z(\lambda+\eta+u))\,d\mu_x'(\lambda+\eta+u).
$$
The choice of the union can depend on $x$, but is fixed as $z,\lambda,t$
vary. We have
\begin{equation}\label{pow:pairs}
 \E_{1\le z\le H}\sup_{\lambda,t}
 \left|\sum_{\mathcal D} C_\eta(z,\lambda,t)
                    \overline{C_{\eta'}(z,\lambda,t)}\right|
 \lesssim_\rho A_0^2 M_0 R^{2(1-2/\rho)}\sum_K v_K(x)^2 .
\end{equation}

\begin{proof}
In this proof set $v_K=0$ on the deleted grid intervals and normalize
the sum of squares of the remaining $v_K$ to one. When the sum vanishes,
all the integrals vanish. Define
$$
 a_{\lambda,\eta}^2=
       \sum_{\dist(K,\lambda+\eta)\le4\varrho}v_K^2,\quad
 B_\lambda^2=\sum_{(\eta,\eta')\in\mathcal D}
                           a_{\lambda,\eta}^2 a_{\lambda,\eta'}^2 .
$$
For given $K,K'$ in the expanded sum, the difference $\eta-\eta'$
lies in a fixed enlargement of $K-K'$ of length $O(\varrho)$.
The enlargement has length at most $20\varrho$, so at most $M_0$ pairs
occur. Each pair of centers allows only boundedly many
$\lambda\in G_H$ for these two grid intervals, so
\begin{equation}\label{pow:mass}
                         \sum_{\lambda\in G_H}B_\lambda^2\lesssim M_0 .
\end{equation}

For any fixed $D\ge2$, on $|u|\le D\varrho$ expand
$$
 e(zu)=\sum_{m\ge0}\frac{(2\pi i z D\varrho)^m}{m!}
                                \left(\frac u{D\varrho}\right)^m.
$$
For $1\le z\le H$ the absolute coefficients sum to at most $\exp(2\pi D)$.
The powers have supremum at most one and total variation at most two
on the indicated interval. Take $D=2$. The paths
$$
 u_{\lambda,\eta,m}(t)=\int_{-2\varrho}^t
        \left(\frac v{2\varrho}\right)^m d\mu_x'(\lambda+\eta+v)
$$
have $\rho$-variation at most a constant times $a_{\lambda,\eta}$.
For fixed $m,m'$ the path of products
$u_{\lambda,\eta,m}\overline{u_{\lambda,\eta',m'}}$ in $\ell^2(\mathcal D)$
has $\rho$-variation at most a constant times $B_\lambda$.
This follows by expanding the differences of a product and using
$\ell^\rho(\ell^2)\le\ell^2(\ell^\rho)$ in norm.

The linear operator
$$
 (u_{\eta,\eta'})\longmapsto
    \sum_{\mathcal D}w_\eta\overline{w_{\eta'}}
             e(z(\eta-\eta'))u_{\eta,\eta'}
$$
has norm $O(A_0^2\sqrt{M_0})$ from $\ell^2(\mathcal D)$ to the
normalized $L^2$ space in $z$ by \eqref{sf:bins} and Cauchy--Schwarz.
The corresponding bound in the supremum norm is $O(A_0^2 R^2)$
by the number of pairs. Apply \eqref{pow:path} to the product paths,
sum the squares in $\lambda$ and use \eqref{pow:mass}.
The joint maximum has normalized $L^2$ norm at most a constant depending on $\rho$ times
$$
 A_0^2 M_0^{1/\rho+1/2}R^{2(1-2/\rho)}
 \le A_0^2 M_0 R^{2(1-2/\rho)} .
$$
Sum the absolutely convergent series in $m,m'$, pass to $L^1$ in
probability measure and restore the normalization to get \eqref{pow:pairs}.
\end{proof}

\subsection{Common intervals for the two families}

For the sets and weights of Section~\ref{sec:sf} we have
\begin{equation}\label{pow:squarefree}
      \|\mathcal M(\mathcal S_R,\Gamma,H_R) f\|_2
                              \lesssim R^{-10^{-10}}\|f\|_2 .
\end{equation}
The constants have the same uniformity as in Proposition~\ref{sf:main}.

\begin{proof}
Write $M(x)$ for the maximal function on the left, $H=H_R$ and
$\varrho=1/H$. By translation invariance,
$\sum_x M(x)^2=\sum_x\E_{1\le z\le H}M(x+z)^2$.
The measure in $M(x+z)$ is $e(z\xi)d\mu_x(\xi)$.
Choose $\rho>2$ so close to two that $1-2/\rho<10^{-11}$.
Fix $x$ and normalize $\sum_K v_K(x)^2=1$.
When the sum is zero all interval integrals vanish.
Write $\theta=\lambda+u$ with $\lambda\in G_H$ and $0\le u<\varrho$.
The interval at $\eta$ then lies within $2\varrho$ of $\lambda+\eta$.

Use the quantities $a_{\lambda,\eta}$ of the preceding proof, now
computed from the currently available intervals. For any shift with
$\sum_{\eta\in\mathcal S_R} a_{\lambda,\eta}^2>R^{-\beta}$,
$\beta=10^{-9}$, remove all its neighboring grid intervals as one
block and record $\lambda$. Repeat until no such shift remains.
The neighboring intervals for distinct centers are disjoint at fixed
$\lambda$, so at most $R^\beta$ blocks are removed.

Restrict first to the remaining intervals. Each requested sum is a
difference of two sums of the prefixes $C_\eta$ above.
Square the modulus of a prefix sum and set $b=\beta/2$.
By \eqref{sf:count} the contribution from pairs with
$q(\eta-\eta')\le R^{1+b}$ is bounded pointwise by
$$
      R^{b+o(1)}\sum_\eta a_{\lambda,\eta}^2\le R^{-b+o(1)} .
$$
Here we bounded each prefix by a constant times
$|\Gamma(\eta)|a_{\lambda,\eta}$ using the bounded variation of
$e(z\xi)$ on each grid interval. For all other pairs use
\eqref{pow:pairs} with $A_0\preceq R^{-1/2}$ and
$M_0\preceq R^{1-b}$ from \eqref{eq:nearby}.
Thus the remaining part costs $\preceq R^{-b/2+(1-2/\rho)}$
in the normalized maximal $L^2$ norm in $z$.

Now fix one removed block, with recorded shift $\lambda_0$,
and restrict the measure to that block. Each of its grid intervals
is within $5\varrho$ of a unique $\lambda_0+\eta_0$ for
$\eta_0\in\mathcal S_R$. Any contributing center must satisfy
$$
           \dist(\eta_0-\eta,\lambda-\lambda_0)\le 10\varrho .
$$
If all such pairs have difference of order greater than $R^{1+\gamma}$,
$\gamma=10^{-5}$, there are at most $R^{1-\gamma+o(1)}$ of them by
\eqref{eq:nearby}. Each integral has modulus at most a constant times
$a_{\lambda,\eta}$ for the original grid masses, by the bounded variation of
$e(z\xi)$ on each grid interval. The neighborhoods of the $\lambda+\eta$ are
disjoint at fixed $\lambda$. Hence by Cauchy--Schwarz this part is bounded
pointwise by $R^{-1/2+o(1)}R^{(1-\gamma)/2}=R^{-\gamma/2+o(1)}$.

Otherwise all such pairs have the same difference $\delta=\eta_0-\eta$ by
the separation after \eqref{eq:nearby}. Change to the exact centers $\lambda_0+\eta_0$.
The new relative interval is $\lambda+u-\lambda_0-\delta+I$ with
the representative near zero, common to all $\eta_0$ and contained
in $[-12\varrho,12\varrho]$. Use the exponential expansion of the
preceding proof with $D=12$. For a fixed $m$, after removing the common
modulation $e(z\lambda_0)$, the prefixes have the form
$$
       \sum_{\substack{\eta_0\in\mathcal S_R\\
                         \eta_0-\delta\in\mathcal S_R}}
       \Gamma(\eta_0-\delta)e(z\eta_0)c_{\eta_0}(t),\quad
 c_{\eta_0}(t)=\int_{-12\varrho}^t
     \left(\frac v{12\varrho}\right)^m d\mu_x'(\lambda_0+\eta_0+v).
$$
The path is independent of $\delta$ and $\lambda$.
Terms missing the requested interval contribute zero to its difference
of prefixes. The $12\varrho$ neighborhoods are disjoint, so the
$\ell^2$-valued $\rho$-variation of the path, extended by zero outside
$\mathcal S_R$, is $O(1)$ by the coordinate estimates and Minkowski.

This sum is $U_\delta c(t)(z)$. Apply \eqref{pow:path} to $U_*$ with
$A\lesssim R^{-\sigma}$, $\sigma=10^{-8}$, from \eqref{sf:max},
and $B\preceq R^{1/2}$ by \eqref{sf:one}.
The triangle inequality for the maximum gives the required difference
inequality. Sum in $m$ and over the removed blocks.
For the normalized data at this $x$ we obtain
$$
 \|M(x+\cdot)\|_{2,H}\preceq R^{-b/2+(1-2/\rho)}
          +R^{\beta-\gamma/2}+R^{\beta-\sigma+(1/2+\sigma)(1-2/\rho)}
                \lesssim R^{-10^{-10}}
$$
after absorbing the small power losses. Restore the original masses
and sum in $x$ using \eqref{pow:car} to prove \eqref{pow:squarefree}.
\end{proof}

\subsection{Stationary residues at prime powers}

Call a positive integer powerful if each of its prime divisors occurs
to exponent at least two. This includes one.
For a powerful integer $b$ define $K_b$ by the finite Fourier expansion
\begin{equation}\label{pow:kernel}
     \Gamma_P(a/b)\ind_{\{(a,b)=1\}}
                 =\sum_{t\bmod b}K_b(t)e(ta/b).
\end{equation}

\begin{lemma}\label{pow:powerful}
There is a nonnegative multiplicative function $\omega_P$ supported on
powerful integers with $\|K_b\|_{\ell^1}\le\omega_P(b)$ for all such $b$.
With $c$ as in Proposition~\ref{pow:main}, for all integers $s\ge1$ and
$Z\ge2$,
\begin{equation}\label{pow:omega}
 \omega_P(b)\lesssim_P b^{-c},\quad
 \sum_{\substack{b\le Z\\s\mid b}}\omega_P(b)
                   \lesssim_{P,\eps} Z^\eps s^{-c}\quad(\eps>0).
\end{equation}
\end{lemma}

\begin{proof}
For $b=p^e$, $e\ge2$, write $r=\lfloor e/2\rfloor$.
In the complete sum with $p\nmid a$, average the translation
$n\mapsto n+p^{e-r}z$ over $z\bmod p^r$.
Since $2(e-r)\ge e$, this inserts precisely the restriction
$p^r\mid P'(n)$. Let $\rho(p^e)$ be the density of these residues.
The complete sum at unit frequencies is the transform of the pushforward
under $P$ of uniform probability restricted to this set, of mass
$\rho(p^e)$. Restricting the transform to units subtracts the average
of the measure over the subgroup of order $p$.
Thus $\|K_{p^e}\|_1\le2\rho(p^e)$. The Chinese remainder theorem makes
\eqref{pow:kernel} a tensor product at coprime moduli, after a permutation
by units. We may take $\omega_P(p^e)=2\rho(p^e)$ for $e\ge2$,
$\omega_P(p)=0$ and $\omega_P(1)=1$.

Set $m=d-1$ and let $v$ be the exponent of $p$ in the leading coefficient
of $P'$. If $r>v$, then
\begin{equation}\label{pow:stationary}
                \rho(p^e)\le m p^{-\lceil(r-v)/m\rceil}.
\end{equation}
Indeed, let $j=\lceil(r-v)/m\rceil$.
If $m+1$ stationary residues $n_i$ were distinct modulo $p^j$,
the leading coefficient of $P'$ would equal
$$
                 \sum_i\frac{P'(n_i)}{\prod_{k\ne i}(n_i-n_k)}
$$
by interpolation. Every term has $p$-adic valuation at least
$r-m(j-1)>v$, a contradiction. This proves \eqref{pow:stationary}
since $j\le r$.

Except at finitely many primes we have
$\omega_P(p^e)\le2m p^{-\max(1,e/(3m))}$, using $\lfloor e/2\rfloor\ge e/3$.
For every $j\ge1$ this gives
$\sum_{e\ge\max(2,j)}\omega_P(p^e)\lesssim_d p^{-j/(3m)}$.
The exceptional primes satisfy the same tail bound with constants
depending on $P$, by \eqref{pow:stationary}.
The first bound of \eqref{pow:omega} follows by multiplication,
absorbing constants per prime with the spare power.
Also $\sum_p\sum_{e\ge2}\omega_P(p^e)p^{-\eps e}<\infty$
for each $\eps>0$, by separating $2\le e\le6m$ and the geometric tail.
In the corresponding Euler product for multiples of $s$ use the tail
bound at each prime dividing $s$. The product of these factors is
$O_P(s^{-c})$, again absorbing constants per prime.
Multiplication by $Z^\eps$ yields the second estimate.
\end{proof}

\subsection{Decimation at a fixed powerful factor}

Fix $b$ powerful and $G\ge2$. Consider the centers $\eta_b+\eta_g$,
where $q(\eta_b)=b$, $q(\eta_g)=g$, $G\le g<2G$, $g$ is squarefree
and $(g,b)=1$. Their weights are
$\Gamma_P(\eta_b)\Gamma_P(\eta_g)$.
For this family, if $H/b\ge H_G$, we have
\begin{equation}\label{pow:decimate}
                 \|\mathcal M f\|_2
                   \lesssim_P\omega_P(b)G^{-10^{-10}}\|f\|_2 ,
\end{equation}
where $\mathcal M$ uses intervals in $[-1/H,1/H]$.
If $\eta_g=0$ is the only second center, the bound is
$O_P(\omega_P(b)\|f\|_2)$ for $H>2b$.

Use \eqref{pow:kernel} to extend the sum over $\eta_b$ to all of
$G_b$. Fix $t\in\{0,\ldots,b-1\}$. For
$\xi=\theta+\eta_b+\eta_g+u$, $u\in I$, we have
$$
        e(t\eta_b)e(x\xi)=e(-t\theta)e(-t\eta_g)e(-tu)e((x+t)\xi).
$$
Write $x+t=by+r$ for $0\le r<b$, and set $f_r(y)=f(by+r)$.
With $\zeta=b(\theta+\eta_g+u)$, Fourier expansion gives
$$
    \sum_{\eta_b\in G_b}\widehat f(\theta+\eta_g+\eta_b+u)
             e(r(\theta+\eta_g+\eta_b+u))=b\widehat{f_r}(\zeta).
$$
This holds first for finitely supported inputs and then in $L^2$.
The factor $b$ cancels the Jacobian. Up to the common phase $e(-t\theta)$
the sum of integrals becomes
\begin{equation}\label{pow:compressed}
 \sum_{\eta_g}\Gamma_P(\eta_g)e(-t\eta_g)
       \int_{b\theta+b\eta_g+bI}\widehat{f_r}(\zeta)e(y\zeta)
             e\left(-\frac{t}{b}(\zeta-b\theta-b\eta_g)\right)\,d\zeta ,
\end{equation}
where the difference in the last exponential is taken in $bI$.
The weight in this relative variable has uniformly bounded supremum
and total variation, so integration by parts reduces the estimate to
common subintervals of $bI$.

Multiplication by $b$ permutes the reduced centers of order $g$.
For $\eta_g'=b\eta_g$ the arithmetic factor in \eqref{pow:compressed}
equals
$$
     \Gamma_P(\eta_g)e(-t\eta_g)
         =\E_{n\bmod g} e\left(\eta_g' b^{-1}(P(n)-t)\right),
$$
with $b^{-1}$ taken modulo $g$. This is exactly the squarefree system
of Section~\ref{sec:sf} with primes dividing $b$ excluded and with
$P_p=b^{-1}(P-t)$ modulo $p$. All exceptional primes lie in the fixed
set of primes at most $d^3$ and prime divisors of the leading coefficient
of $P$. Apply \eqref{pow:squarefree} since $b/H\le1/H_G$.
Summing the squared estimates over $r$ uses $\sum_r\|f_r\|_2^2=\|f\|_2^2$.
Then sum in $t$ using $\|K_b\|_1\le\omega_P(b)$ from Lemma~\ref{pow:powerful}.
This proves \eqref{pow:decimate}. For a single second center zero the
same argument uses the single-interval estimate after \eqref{pow:car}.

\subsection{Summing the powerful denominators}

Let $\mathcal B$ be any subset of the powerful integers in $[B,2B)$,
$B\ge2$. We allow deletion of whole denominators, retaining all reduced
numerators for every $b\in\mathcal B$. We prove
\begin{equation}\label{pow:pureshell}
 \left\|\mathcal M\left(
 \{\eta:q(\eta)\in\mathcal B\},\Gamma_P,H_B^+\right)f\right\|_2
                   \lesssim_P B^{-c^2/8}\|f\|_2 .
\end{equation}
Here $\preceq$ permits losses $B^\eps$ for every $\eps>0$.
We assume $B$ sufficiently large.

Write $H=H_B^+$, $\varrho=1/H$ and $\theta=\lambda+u$ with
$\lambda\in G_H$ and $0\le u<\varrho$. The integration intervals
relative to $\lambda+\eta$ lie in $[-2\varrho,2\varrho]$.
Before squaring the sum we pass to prefixes $[-2\varrho,t]$ at
the cost of a factor two in the maximal estimate. This ensures that
both factors of every product use the same endpoint.
Let $T_b(\lambda,t)$ denote the sum of these prefix integrals of order
$b$, including their weights, as a function of $x$.
By the last assertion of \eqref{pow:decimate} with $H/2$ in place of $H$,
\begin{equation}\label{pow:one}
             \|\sup_{\lambda,t}|T_b(\lambda,t)|\|_2
                        \lesssim_P\omega_P(b)\|f\|_2 .
\end{equation}

Set $Y=B^{c/2}$. In the squared modulus separate pairs with $(b,b')>Y$.
The coefficients $\nu_s=\sum_{a\mid s,\,a>Y}\mu(s/a)$ vanish for $s\le Y$
and satisfy $|\nu_s|\le\tau(s)$. M\"obius inversion gives
$$
 \sum_{\substack{b,b'\in\mathcal B\\ (b,b')>Y}} T_b\overline{T_{b'}}
                  =\sum_{s>Y}\nu_s\left|\sum_{b\in\mathcal B,\,s\mid b}T_b\right|^2 .
$$
Take absolute values and the supremum in $\lambda,t$.
By \eqref{pow:one} the $\ell^1_x$ norm is bounded up to $B^{o(1)}$ by
$$
           \sum_{Y<s<2B}
              \left(\sum_{b\in\mathcal B,\,s\mid b}\omega_P(b)\right)^2
                                     \|f\|_2^2
                     \preceq Y^{-c}\|f\|_2^2.
$$
Indeed the largest inner sum is $\preceq Y^{-c}$ by \eqref{pow:omega}
and their sum over $s$ is at most $\sum_{b\in\mathcal B}\tau(b)\omega_P(b)
\preceq1$.

For the other pairs, let $\eta,\eta'$ have orders $b,b'$ and suppose
$k=(b,b')\le Y$. Write $b=km$, $b'=kn$. With
$D=q(\eta-\eta')$ we have $mn\mid D$ by reduction to the common
denominator $kmn$. Thus for each $k$ there are at most $\tau(D)^2$
choices for $m,n$. For each such choice the number of pairs realizing
a given difference is at most $k$, by the intersection of the two
cosets. Summing in $k$ gives multiplicity $M_0\preceq Y^2$.
Here we use the longer length $H_B^+$. By the separation after \eqref{sf:bins}
an arc of length $100/H_B^+$ contains at most one distinct difference,
so the same bound holds on the whole arc.
Also $|\Gamma_P(\eta)|\le\omega_P(b)\lesssim_P B^{-c}$.
We can therefore apply \eqref{pow:pairs} with scale $B$ and the set of
pairs with $(b,b')\le Y$. In the $\ell^1_x$ norm of the maximum of
the absolute contribution of these pairs, replace $x$ by $x+z$ and
average over $1\le z\le H$. The measure at $x+z$ is exactly
$e(z\xi)d\mu_x(\xi)$, so \eqref{pow:pairs} applies to this inner average
with $\mu_x'=\mu_x$. Summing over $x$ and using \eqref{pow:car} gives
the estimate
$$
 \left\|\sup_{\lambda,t}\left|
 \sum_{\substack{b,b'\in\mathcal B\\ (b,b')\le Y}}
 T_b(\lambda,t)\overline{T_{b'}(\lambda,t)}\right|\right\|_1
 \preceq B^{-2c+2(1-2/\rho)}Y^2\|f\|_2^2 .
$$
Choose $\rho>2$ with $1-2/\rho<c/100$.
This bound and the previous one with $Y^{-c}=B^{-c^2/2}$ prove
\eqref{pow:pureshell} upon taking a square root and absorbing small
power losses.

\subsection{The full interval estimate and smooth major arcs}

\begin{proof}[Proof of Proposition~\ref{pow:main}]
The stronger assertion for squares is family (ii) of \eqref{pow:squarefree}.
For the general bound, every denominator $q$ has a unique factorization $q=bg$ where $b$
is powerful, $g$ is squarefree and $(b,g)=1$. Each center is uniquely
$\eta_b+\eta_g$ with the indicated orders and the complete sum is
the product of the two factors. Set $\alpha=c^2/100$. We may assume
$R^\alpha\ge2$ and $R^{1-\alpha}/2\ge2$, since the bounded range is
covered by the single-interval estimate summed over all centers.
For $b\le R^{1-\alpha}$ fix $b$ and take $G=R/b\ge R^\alpha$.
The allowed $g$ are exactly the squarefree integers in $[G,2G)$ coprime
to $b$. We have $H_R^+\ge b H_G$, since $G\ge2$ implies
$b\lceil G^{3.001}\rceil\le bG^{4.001}\le R^{4.001}$.
Denoting this contribution to the operator norm by $B_{\rm small}$,
we obtain from \eqref{pow:decimate} and \eqref{pow:omega} that
$$
 B_{\rm small}\lesssim_P\sum_{b\le R^{1-\alpha}}
                       \omega_P(b)(R/b)^{-10^{-10}}
                        \preceq R^{-\alpha\,10^{-10}}.
$$
In the complementary range $b>R^{1-\alpha}$ we have $g<2R^\alpha$.
Fix $g$ and $\eta_g$ and apply \eqref{pow:pureshell} with $B=R/g$,
retaining just the denominators $b>R^{1-\alpha}$ coprime to $g$.
The frequency $\eta_g$ only changes the shift, $|\Gamma_P(\eta_g)|\le1$,
and $H_R^+\ge H_B^+$. There are $O(R^{2\alpha})$ possible values of $\eta_g$.
This contribution is $O_P(R^{2\alpha-(1-\alpha)c^2/8})$.
Both estimates give \eqref{pow:interval}.
\end{proof}

\begin{corollary}\label{pow:weyl}
With the notation of \eqref{eq:mainarc} define
\begin{equation}\label{pow:symbol}
 (\mathcal H_R,\omega,\sigma)=
 \begin{cases}
 (H_R,3.002,10^{-10}) &\text{if $P(n)=n^2$},\\
 (H_R^+,4.002,\sigma_P)&\text{otherwise}.
 \end{cases}
\end{equation}
There exists $N_0=N_0(P,\psi)$ such that for $R\ge2$ we have
\begin{equation}\label{pow:smooth}
 \left\|\sup_{\substack{\theta\in\T,\ N\ge N_0(P,\psi)\\N^d\ge R^\omega}}
         |M_{N,R}^\theta f|\right\|_{\ell^2(\Z)}
                   \lesssim_{P,\psi,\zeta} R^{-\sigma}\|f\|_2 .
\end{equation}
For $R=1$ take $\Xi_1=\{0\}$ and $\Gamma_P(0)=1$.
The same bound holds with the power of $R$ replaced by one.
\end{corollary}

\begin{proof}
The normalized polynomials $P(Nt)/N^d$ have derivative bounded away from
zero on the support of $\psi$ when $N$ is large, and all fixed derivatives
are bounded there. Thus $\Phi_{N,P}$ is uniformly Schwartz, by integration
by parts also after differentiating in $u$.
The supremum norm and total variation of
$\zeta_R(t)\Phi_{N,P}(N^d t)$ are uniformly bounded.
On $|t|\le1/\mathcal H_R$ apply integration by parts against the sum of
the partial integrals at shift $-\theta$. The weight is the same at each
center, so \eqref{pow:interval} controls this part, even with the supremum
over $N$ and $\theta$.
On the two remaining components the supremum norm and total variation
of the weight are $O_{P,\psi,\zeta,A}(R^{-A})$ for every fixed $A>0$,
since $N^d/\mathcal H_R\ge R^{0.001}/2$.
Apply the single-interval estimate following \eqref{pow:car} at each
of the $O(R^2)$ centers and sum. The single-interval estimate alone
gives the assertion for $R=1$.
\end{proof}

\section{The remainder and pointwise convergence}\label{sec:end}

\subsection{An estimate at one frequency}

We prove Theorem~\ref{th:error}. Recall that $P$ has integer coefficients
and degree $d\ge2$, and $L=N^d$. There is a constant $c_P>0$ such that
\begin{equation}\label{eq:one}
 \|E_N^\theta\|_{\ell^2\to\ell^2}+
 L^{-1}\|\partial_\theta E_N^\theta\|_{\ell^2\to\ell^2}
                    \lesssim N^{-c_P}.
\end{equation}
To see this, write $\lambda=\xi+\theta$ and $\kappa=1/40$.
Suppose first that $\lambda=a/q+u$ modulo one with $(a,q)=1$,
$q\le N^\kappa$ and $|u|\le N^\kappa/L$. Summing on residue classes
modulo $q$ gives
$$
 \frac1N\sum_n\psi(n/N)e(\lambda P(n))
  =\Gamma_P(a/q)\Phi_{N,P}(Lu)
               +O\left(\frac{q(1+L|u|)}{N}\right).
$$
Indeed the error in each Riemann sum with mesh $q/N$ is bounded
by the mesh times the total variation of $\psi(t)e(uP(Nt))$.
The cutoff for this center is one. Other retained centers are at
least $(2qN^{1/20})^{-1}$ from $a/q$, so their total contribution
decays faster than any inverse power of $N$ by the uniform Schwartz
bounds from Corollary~\ref{pow:weyl}.

For completeness, the minor arc bound follows directly from the scalar
case of \cite[Theorem~4]{Leng}. Suppose a normalized weighted sum on the
left above has modulus greater than $N^{-\epsilon}$ for a small fixed $\epsilon>0$.
The integral formula for $\psi$ in Section~\ref{sec:pet} gives $M\lesssim N$
with
$$
 \left|\sum_{n=1}^M e(\lambda P(n))\right|\gtrsim N^{1-\epsilon}.
$$
Thus $M\gtrsim N^{1-\epsilon}$ and the absolute mean is at least a fixed constant
times $N^{-\epsilon}$. Use the circle with filtration of degree $d$, step one,
and the nonzero character $e(t)$. For sufficiently small $\epsilon$ the short
interval alternative is excluded, and a nonzero integer $\ell$ satisfies
$$
 |\ell|\lesssim N^{C_d\epsilon},\quad
 \|\ell\lambda P\|_{C^\infty[I_M]}\lesssim N^{C_d\epsilon}.
$$
Here $I_M=[M]$. Reading off the coefficient of $\binom nd$ gives
$$
 \|d!\,a_d\ell\lambda\|_\T\lesssim M^{-d}N^{C_d\epsilon}
       \lesssim N^{-d+(C_d+d)\epsilon}.
$$
Take $(C_d+d+1)\epsilon<\kappa$. The denominator $d!\,|a_d\ell|$ is at most
$N^\kappa$ for large $N$ and the error is at most $N^\kappa/L$.
Hence this frequency belongs to the previous case.

On this complement all retained centers of order $q\le N^\kappa$ are in
the Schwartz tail. For the others write $q=bg$ as in the proof of
Proposition~\ref{pow:main}. By Lemmas~\ref{sf:correlation} and~\ref{pow:powerful},
$$
 |\Gamma_P(\eta)|\lesssim_P b^{-c}g^{-1/2+1/8}\le q^{-c},
 \quad c=1/(8(d-1)).
$$
In this estimate the finitely many exceptional primes in the squarefree part
cost a fixed constant. At most one cutoff per dyadic range is nonzero by
separation, so summation over $O(\log N)$ ranges still gives a power saving.

The derivative divided by $L$ replaces $\psi(t)$ by
$2\pi i P(Nt)\psi(t)/L$, still uniformly smooth with the same support.
The preceding argument uses only uniform support, supremum and first derivative
bounds for the weight at the prefix extraction. When the derivative falls on a cutoff, $L|v_\eta|\gtrsim L/R^2$,
and rapid decay absorbs the derivative. Plancherel now proves
\eqref{eq:one}.

\subsection{Frequent and infrequent choices}

Translate $J$ to $[L]$, translating the input by the same amount.
By homogeneity take $\|f\|_2=\sqrt L$. Choose $\theta_x$ attaining the supremum
of $|E_N^\theta f(x)|$ at each $x\in J$, which exists by continuity.
Divide the circle into $L$
equal half-open intervals and fix $0<b<\min(c_P,1/20)$. An interval
is heavy if more than $L N^{-b}$ choices fall in it, counted with
multiplicity. For any such interval $D$ with midpoint $\theta_D$,
the fundamental theorem of calculus gives
$$
 \left\|\sup_{\theta\in D}|E_N^\theta f|\right\|_2
 \le\|E_N^{\theta_D}f\|_2+
              \int_D\|\partial_\theta E_N^\theta f\|_2\,d\theta
 \lesssim N^{-c_P}\|f\|_2 .
$$
Square and sum over at most $N^b$ heavy intervals. By Cauchy--Schwarz
and the normalization of $f$, the contribution from these choices to
\eqref{eq:err} is $O(N^{b/2-c_P})$.

Let $S$ consist of the remaining points. If
$\sum_{x\in S}|T_N^{\theta_x}f(x)|\ge L(\log N)^{-A}$, choose $a$
supported on $S$ to align the summands. Apply Proposition~\ref{prop:cluster}
with $\delta=(\log N)^{-A}$ and $B=A$. It gives at least $L/K$ choices in an arc of length $K/L$. Such an arc
intersects at most $K+2$ intervals, so we would have
$L/K\le(K+2)LN^{-b}$. This is impossible for large $N$.

For the subtracted terms with $N^{b/10}<R\le N^{1/20}$,
Corollary~\ref{pow:weyl} applies since $L\ge R^{4.002}$. Their
total contribution to the normalized sum is
$O(N^{-b\sigma_P/10})$ by the geometric series. For smaller $R$,
Cauchy--Schwarz and the uniform Schwartz bounds give
$$
 \sup_{\theta\in D}|M_{N,R}^\theta f(x)|^2
 \lesssim \frac{R^2}{L}\int_\T|\widehat f(\xi)|^2
       \sum_{\eta\in\Xi_R}(1+L\|\xi+\theta_D-\eta\|_\T)^{-3}\,d\xi .
$$
Indeed the sum of weights has integral $O(R^2/L)$ and dominates
the modulus of the multiplier up to a fixed factor. For each $\xi,\eta$
the weight sums to $O(1)$ over the equally spaced midpoints. Using
the multiplicity bound on $S$ gives
$$
     \sum_{x\in S}|M_{N,R}^{\theta_x}f(x)|^2
                          \lesssim R^4N^{-b}\|f\|_2^2 .
$$
Summing the square roots over $R\le N^{b/10}$ and applying
Cauchy--Schwarz in $x$ gives a bound $O(N^{-3b/10})$ for their contribution
to the normalized average. This proves \eqref{eq:err}.

For $P(n)=n^2$ the terms added in passing from $E_N^\theta$ to
$E_{N,\sqrt N}^\theta$ have $N^{1/20}<R\le\sqrt N$ and satisfy
$R^{3.002}\le N^2$. The stronger estimate for squares in
Corollary~\ref{pow:weyl} gives
$$
 L^{-1}\sum_{x\in J}\sup_\theta
 |(E_{N,\sqrt N}^\theta-E_N^\theta)f(x)|
 \lesssim L^{-1/2}\|f\|_2
             \sum_{\substack{R>N^{1/20}\\R\ {\rm dyadic}}}R^{-10^{-10}} .
$$
This saves a fixed positive power of $N$ and proves the asserted square estimate.

\subsection{Localizing the input}

For a single center of \eqref{eq:mainarc}, replace
$\zeta_R(u)\Phi_{N,P}(Lu)$ by $\sum_{j\in\Z}\Phi_{N,P}(L(u+j))$.
The error on $[-1/2,1/2]$, with its first two derivatives, is
$O_A(N^{-A})$ for every $A$ since $L/R^2\ge N$. The error is smooth across the endpoints.
Two integrations by parts give an $O_A(N^{-A}(1+|k|)^{-2})$ bound at
Fourier index $k$, which is absolutely summable with the same power saving.
There are only polynomially many centers. The
periodization has coefficient at $k$ equal to $L^{-1}W_N(k/L)$,
where $W_N$ is the density of the image of $\psi(t)\,dt$ under
$t\mapsto P(Nt)/L$. This follows by unfolding and Fourier inversion.
On a compact interval in $(0,\infty)$ containing the support in its
interior these maps converge smoothly to $t\mapsto a_dt^d$ and the
limiting derivative is bounded away from zero. The change of variables
formula, with the absolute value of the derivative in the denominator,
gives a common compact support and uniform convergence of $W_N$ to the
limiting density $W$. Indeed the inverse maps converge uniformly on a compact
neighborhood of the image of the support, and all densities vanish outside it.

The coefficients of $T_N^\theta$ vanish beyond a fixed multiple of $L$.
Hence on $[L]$ the restriction of a bounded input to
$[-C_6L,C_6L]$ changes either remainder by at most
$O_A(N^{-A})\|f\|_\infty$ once $C_6$ is sufficiently large.
The restricted input has $\ell^2$ norm $O(\sqrt L\|f\|_\infty)$.
The bounds already proved for that input give the bounded versions of
Theorem~\ref{th:error}.

\subsection{Transfer to probability preserving systems}

We prove Theorem~\ref{th:ww} first for invertible ergodic $T$, bounded $f$
and $P\in\Z[t]$ of degree $d\ge2$. Interpret a smooth multiplier $m$ on the
system as the operator
$$
 \sum_{k\in\Z}\widehat m(k) f(T^kx),\quad
 \widehat m(k)=\int_\T m(\xi)e(-k\xi)\,d\xi .
$$
On a set of full measure the complete orbit of $f$ is bounded by
$\|f\|_\infty$. Apply the bounded version of Theorem~\ref{th:error} to the
sequence $k\mapsto f(T^kx)$ and integrate. Each translate of the output has
the same integral by invariance. It follows that
$$
 \left\|\sup_{\theta\in\T}|E_N^\theta f|\right\|_{L^1(\mu)}
 \lesssim_A (\log N)^{-A}\|f\|_\infty .
$$
The supremum here is measurable since it suffices to use a countable dense
set of frequencies. Indeed a translated symbol has Fourier coefficients
$e(k\theta)\widehat m(k)$ with summable absolute values independent of
$\theta$. Taking $A>1$ and summing in $N=2^j$ gives almost everywhere
decay of the supremum along these lengths.

We also have
\begin{equation}\label{eq:trans}
 \left\|\sup_{\substack{N\ge N_0,\ N^d\ge R^{4.002}\\ \theta\in\T}}
       |M_{N,R}^\theta f|\right\|_{L^2(\mu)}
 \lesssim R^{-\sigma_P}\|f\|_{L^2(\mu)}.
\end{equation}
To see this, fix a finite family of parameters. Truncate its kernels to
$|k|\le D$ and denote the sum of all discarded absolute coefficients by
$\epsilon_D$. Young's inequality and Corollary~\ref{pow:weyl} bound the
truncated maximal operator on $\ell^2$ by $C R^{-\sigma_P}+\epsilon_D$.
Apply this estimate to the orbit on $[1-D,M+D]$ extended by zero, retaining
the output on $[1,M]$. Integrating and dividing by $M$ gives a bound for
the squared $L^2(\mu)$ norm of the truncated maximum of
$$
 (1+2D/M)(C R^{-\sigma_P}+\epsilon_D)^2\|f\|_{L^2(\mu)}^2 .
$$
First let $M$ tend to infinity. The discarded tails on the system cost at most
$\epsilon_D\|f\|_2$ in norm by invariance. Now let $D$ tend to infinity and use
monotone convergence over finite families with frequencies in a countable dense
set. Continuity as above proves \eqref{eq:trans}. Its right side is summable
over dyadic $R$, so the sum of the maximal functions is finite almost everywhere.

\subsection{The continuous spectrum and sharp cutoffs}

Suppose $\E(f\mid\mathcal K)=0$. For fixed $R$, the periodization above and
$W_N\to W$ uniformly express $M_{N,R}^\theta f(x)$, up to an error tending to zero
uniformly in $\theta$, as
$$
 \sum_{\eta\in\Xi_R}\Gamma_P(\eta)
     \frac1L\sum_{k\in\Z} W(k/L)e(k(\theta-\eta))f(T^kx).
$$
The sign of $\theta-\eta$ comes from translation of the multiplier. The error
from replacing $W_N$ by $W$ is bounded by
$O_R(\|W_N-W\|_\infty\|f\|_\infty)$ since only $O(L)$ terms occur.

For the ordinary forward averages, van der Corput's inequality followed by
Birkhoff's theorem gives, for every positive integer $H$,
$$
 \begin{aligned}
 \limsup_{M\to\infty}\sup_{\beta\in\T}
 \left|\frac1M\sum_{k=1}^M e(k\beta) f(T^k x)\right|^2
 &\le \frac{C}{H}\|f\|_\infty^2
     +\frac{C}{H}\sum_{h=1}^H|\langle f\circ T^h,f\rangle| .
 \end{aligned}
$$
In each correlation the phase contributes only the scalar $e(h\beta)$, so the
Birkhoff conclusions needed here involve just countably many functions.
The spectral measure $\nu_f$ of the Koopman operator at $f$ has no atoms by
orthogonality to all eigenfunctions. Therefore
$$
 \frac1H\sum_{h=1}^H|\langle f\circ T^h,f\rangle|^2
 =\int_{\T^2}\frac1H\sum_{h=1}^H e(h(u-v))\,d\nu_f(u)\,d\nu_f(v)
 \longrightarrow 0.
$$
The integrand is bounded by one and tends to zero off the diagonal, which has
product measure zero. Cauchy--Schwarz now gives uniform decay of the forward
averages. Apply the same proof to $T^{-1}$ for the backward averages.
Differences of initial sums handle each interval in $k/L$. Uniform approximation
on a common compact support by step functions, with error controlled by
$\|f\|_\infty$, proves the desired decay for the weight $W$.

For fixed $R$ we have thus proved almost everywhere decay uniformly in $\theta$.
For $R\le N^{1/20}$ the restriction $N^d\ge R^{4.002}$ in \eqref{eq:trans}
holds. The summable maximal functions in that estimate control the entire tail
beyond any fixed dyadic cutoff. Including the remainder gives
$$
 \lim_{j\to\infty}\sup_\theta |T_{2^j}^\theta f(x)|=0
 \quad\text{almost everywhere}.
$$

For each rational $t\in[1,2]$ choose a sequence of smooth weights supported
compactly in $(0,\infty)$ tending to $\ind_{(0,t]}$ in $L^1(\R)$.
Take the intersection of the full measure sets for this countable family.
The limsup error for a fixed approximation $\psi$ is at most
$\|f\|_\infty\|\ind_{(0,t]}-\psi\|_1$, by convergence of the Riemann sums
for the absolute difference. Thus the sums up to $t2^j$, normalized by $2^j$,
tend to zero uniformly in frequency. A finite rational mesh of spacing at most
$\epsilon$ in $[1,2]$ leaves an error at most $(\epsilon+2^{-j})\|f\|_\infty$.
For $2^j\le N\le2^{j+1}$ the final change of normalization costs a factor
$2^j/N\le1$. Letting $j\to\infty$ and then $\epsilon\to0$ proves \eqref{eq:zero}.

If $P(n)=an+b$ with $a,b\in\Z$ and $a\ne0$, write the sum over the interval
with endpoints $a+b,aN+b$, imposing the congruence $k\equiv b\bmod |a|$.
Its indicator is $|a|^{-1}\sum_{j=0}^{|a|-1}e(j(k-b)/|a|)$.
The ordinary forward and backward estimates, applied to an interval of
length $O_a(N)$ with a fixed endpoint, again give \eqref{eq:zero}.

\subsection{Eigenfunctions and approximation}

For an eigenfunction with eigenvalue $e(\alpha)$ choose a full measure set
where all the integer orbit identities hold. For nonconstant $P$ the averages
there are $f(x)$ times the scalar means of $e((\theta+\alpha)P(n))$.
Periodicity applies when $\theta+\alpha$ is rational. Otherwise the leading
coefficient of the phase is irrational. Successive applications of van der
Corput's inequality at fixed nonzero lags reduce convergence to zero to the
geometric sum for an irrational linear phase. This is a deterministic argument
valid for every $\theta$ on the same set.

In an ergodic system a nonzero eigenfunction has constant absolute value.
Products and conjugates of normalized eigenfunctions are again eigenfunctions.
Their linear span is dense in $L^p(\mathcal K)$ for $1<p<\infty$. Indeed
trigonometric polynomials in any finite family approximate continuous functions
of that family uniformly, and continuous functions are dense for its joint
probability law on a torus. The monotone class theorem then gives the stated
density for the generated $\sigma$-algebra.

For $1<p<\infty$ Bourgain's maximal theorem \cite[Theorem~1, (1.7)]{Ba} gives
\begin{equation}\label{eq:positive}
 \left\|\sup_N A_{N,P}^0 |u|\right\|_p\lesssim_{p,P}\|u\|_p .
\end{equation}
It applies to integer coefficient polynomials, with a constant term absorbed
by translating the input and negative leading coefficient handled using $T^{-1}$.
The absolute error in replacing $f$ by $v$ is bounded simultaneously in $N,\theta$
by $\sup_N A_{N,P}^0 |f-v|$. Approximate the factor part by finite sums of
eigenfunctions. For a function of conditional expectation zero, truncate and
subtract the conditional expectation of each truncation. Contractivity ensures
convergence in $L^p$. In both approximations choose errors with summable norms.
By \eqref{eq:positive} the corresponding maximal errors tend to zero almost
everywhere. The Cauchy criterion on this set yields simultaneous convergence,
and the same error bound preserves \eqref{eq:zero} on its indicated subspace.
For $p=\infty$ use $p=2$.

If $D$ clears the denominators of an integer-valued $P\in\Q[t]$, the polynomials
$P_r(m)=P(D(m-1)+r)$ for $1\le r\le D$ have integral coefficients.
Every positive power of $m$ receives a factor $D$ and $P(r-D)$ is an integer.
Each nonconstant $P_r$ has the degree of $P$. Splitting the sum in \eqref{eq:samples}
among these progressions gives the corresponding averages starting at $m=1$,
each with a proportion tending to $1/D$. This proves both conclusions for such $P$
and gives \eqref{eq:positive} by a finite sum of maximal functions.
A constant polynomial gives a constant sequence of averages. Countability of
$\Q[t]$ allows a single full measure set for all the polynomials.

\subsection{General systems}

The original probability space need not be standard. For an invertible system
map each point to the orbit $(f(T^k x))_{k\in\Z}$ in $\C^\Z$, equipped with
the stationary probability law of this process. For a noninvertible system
first take the forward orbit on $\C^{\Z_{\ge0}}$, then its two-sided stationary
extension. For every finite set of indices the extension law is given by shifting
all of them into the nonnegative integers. Stationarity gives consistency and
the extension theorem gives the required probability measure.

On the two-sided space use ergodic decomposition for the shift.
The zeroth coordinate belongs to the required $L^p$ on almost every component
by integration, or by essential boundedness if $p=\infty$. For each admissible
$P$, failure of the Cauchy criterion for some frequency is a projection onto
the sequence space of a Borel subset of its product with $\T$. Indeed, for
fixed $\theta$ the tests use countable unions and intersections of inequalities
between finite averages, jointly Borel in the sequence and $\theta$.
Let $E$ be the countable union of these projections over $P$. It is analytic
and hence measurable for the completion of every Borel probability.
Choose Borel $B\subseteq E\subseteq C$ with $C\setminus B$ null for the
stationary law. By the ergodic result $B$ is null for almost every component.
Ergodic decomposition gives $B$ and hence $C$ global measure zero.
For a forward process the exceptional event is the pullback of the corresponding
one-sided analytic set since all times are nonnegative. Taking Borel inner and
outer approximations of equal measure on the one-sided space gives a Borel
null superset there as well. The orbit map now pulls back a Borel null superset
in either case. This proves the first conclusion of Theorem~\ref{th:ww}.

For \eqref{eq:zero} suppose finally that $T$ is ergodic and noninvertible.
Start with bounded $f$ of conditional expectation zero on $\mathcal K$.
The forward process is an ergodic factor, and its two-sided extension is
ergodic. In fact an invariant set in the extension can be approximated in measure
by finite cylinder sets. Shifting each cylinder into the future preserves the
approximation error by invariance, so the set is future measurable modulo null
sets and has probability zero or one.

For each $\beta\in\T$ the mean ergodic theorem for the isometry
$u\mapsto e(\beta)u\circ T$ gives convergence of its Ces\`aro averages at
$f$ to zero in $L^2$. Its fixed space consists of eigenfunctions of eigenvalue
$e(-\beta)$. The squared norms in the extension coincide with those on the original system,
since their expansions involve just the nonnegative lag correlations and their conjugates. Hence the zeroth coordinate
has zero projection onto every eigenspace of the extended shift and thus onto
its Kronecker factor. The invertible ergodic result applies. The uniform limit
event is Borel in the forward coordinates, since the supremum for each finite
average can be taken over a countable dense set. We can therefore pull it back
to the original space. The maximal inequality \eqref{eq:positive} also passes
through the stationary extension for each admissible $P$, using the forward
process of the input to that inequality. The same truncation and subtraction
of conditional expectations as above complete the proof.

\medskip
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.

\Needspace{11\baselineskip}

\end{document}